\documentclass[a4paper,11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,xcolor,float}
\usepackage[margin=1in]{geometry}
\usepackage{url}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=green!35!black,urlcolor=blue!50!black]{hyperref}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{maincorollary}[maintheorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}

\allowdisplaybreaks[2]

\newcommand{\E}{\mathbb{E}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\U}{\mathbb{U}}
\newcommand{\Qlaw}{\mathbb{Q}}
\newcommand{\e}{\mathrm{e}}
\newcommand{\dif}{\mathrm{d}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\T}{\mathsf{T}}
\newcommand{\pmk}{\mathfrak{m}}

\DeclareMathOperator{\Col}{Col}
\DeclareMathOperator{\per}{per}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Var}{Var}

\DeclareMathOperator{\inj}{inj}
\DeclareMathOperator{\homm}{hom}

\newcommand{\leanname}[1]{\texttt{\detokenize{#1}}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\Hcl}{\mathcal{H}}
\newcommand{\Sf}{\mathcal{S}}
\newcommand{\Cf}{\mathcal{C}}
\newcommand{\Wp}{\mathfrak{W}}
\newcommand{\Pp}{\mathsf{p}}
\newcommand{\Wt}{\mathsf{W}}
\newcommand{\av}{\mathrm{av}}
\newcommand{\piq}{\bar{\pi}}
\DeclareMathOperator{\KL}{KL}
\DeclareMathOperator{\Def}{Def}

\pdftrailerid{}
\hypersetup{pdftitle={One-factorizations of dense pseudorandom regular graphs},pdfauthor={Emma Vine},pdfdisplaydoctitle=true}

\begin{document}

\title[One-factorizations of dense pseudorandom graphs]{One-factorizations of dense pseudorandom\\ regular graphs: an asymptotic formula}
\author{Emma Vine}
\email{emma.vine000@gmail.com}

\begin{abstract}
Let $G$ be a $g$-regular graph on $N=2n$ vertices with $g\ge c_0N$, and suppose that every eigenvalue of its adjacency matrix other than the trivial one $g$ is at most $gN^{-\delta}$ in absolute value. We give the number of partitions of its edge set into numbered perfect matchings up to a factor $1+o(1)$, uniformly over such graphs: it is an explicit function of $N$ and $g$ times $\exp((g-1)\gamma)$, where $\gamma$ is an explicit series in the traces of the powers of the centred adjacency matrix. Equivalently it is asymptotic to $P_g\,(Z(G)/z_g)^{g-1}$, where $Z$ counts perfect matchings, $z_j$ is the mean of $Z$ over all $j$-regular graphs on $N$ vertices and $P_g=z_1\cdots z_g$. This extends our formula for the complete graph. Bipartite graphs do not satisfy the hypothesis. This theorem, with the explicit formula, the formula for $Z(G)$ and a consequence for the union of a set of colours, has been formally verified in Lean~4. We also show, without any pseudorandomness assumption, that for every degree between $\lfloor N^{1/200}\rfloor$ and $N-1-\lfloor N^{1/200}\rfloor$ all but a proportion $o(1)$ of the regular graphs have $\Col(G)=(1+o(1))\,P_g$; for degrees at most $N^{1/10}$ this second statement follows from a theorem of Portier. This second statement has also been formally verified.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The theorem}
All graphs are simple and labelled on $[N]=\{1,\dots,N\}$, and $N=2n$ is even. For a graph $G$ let $Z(G)$ be the number of its perfect matchings and $\Col(G)$ the number of \emph{ordered} partitions of its edge set into perfect matchings, that is, of proper edge colourings with numbered colours $1,\dots,g$ when $G$ is $g$-regular. (The number of one-factorizations without an order is $\Col(G)/g!$.)

\emph{The hosts.} Let $\mathbf J$ be the all-ones $N\times N$ matrix and $\Pi=\mathbf J/N$. Fix constants $c_0>0$ and $0<\delta<1/10$. The class $\Hcl=\Hcl_N(c_0,\delta)$ consists of the $g$-regular graphs $G$ on $[N]$, with adjacency matrix $A$, such that
\begin{equation}\label{eq:host}
 g\ge c_0N\qquad\text{and}\qquad\|R\|\le N^{-\delta},\qquad R=\frac Ag-\Pi,
\end{equation}
where $\|\cdot\|$ is the operator norm (unless stated otherwise all matrix norms below are operator norms). Since $G$ is regular, $\|R\|=\lambda/g$, where $\lambda$ is the largest absolute value of an eigenvalue of $A$ on the orthogonal complement of the constant vectors.

\emph{Reference quantities.} Let $z_j$ be the average of $Z(H)$ over all $j$-regular graphs $H$ on $[N]$, and $P_j=\prod_{i\le j}z_i$. Put
\[
 \pmk=(N-1)!!,\qquad q=\frac Ng-1,\qquad c=\sqrt2\,\e^{1/4},\qquad W(g)=\Bigl(\frac{g!}{g^{g/2}}\Bigr)^{N},
\]
and, with $M_*=(\mathbf J-I)/(N-1)-A/g$,
\begin{equation}\label{eq:gamma}
 \gamma_*=\sum_{l\ge3}\frac{\tr M_*^l}{2l}-\frac{q^2}{4N}.
\end{equation}
The series converges for large $N$, and $\gamma_*=O(N^{-\delta})$.

\begin{maintheorem}\label{thm:main}
Fix $c_0>0$ and $\delta\in(0,1/10)$. As $N\to\infty$ through even integers, uniformly over $G\in\Hcl_N(c_0,\delta)$, $g$ denoting the degree of $G$:
\begin{enumerate}
\item[(i)] \quad$\displaystyle\Col(G)=(1+o(1))\,P_g\Bigl(\frac{Z(G)}{z_g}\Bigr)^{g-1}$;
\item[(ii)] \quad$\displaystyle Z(G)=\pmk\Bigl(\frac gN\Bigr)^{n}\exp\Bigl(\frac12+\frac q4+\sum_{l\ge3}\frac{(-1)^l\tr R^l}{2l}-\frac{q^2+2q}{6N}+o(N^{-1})\Bigr)$;
\item[(iii)] \quad$\displaystyle\Col(G)=(1+o(1))\,c^{\,g-1}\,W(g)\,\exp\Bigl(-\frac g{6N}+(g-1)\gamma_*\Bigr)$.
\end{enumerate}
\end{maintheorem}

All three parts, and Corollary~\ref{cor:union} below, have been formally verified in Lean~4 (Section~\ref{ss:lean}).

Order of the constants: $c_0$ and $\delta$ are fixed first; for every $\eps>0$ there is $N_0=N_0(c_0,\delta,\eps)$ such that each relative error is at most $\eps$ for all even $N\ge N_0$ and all $G\in\Hcl_N(c_0,\delta)$. The degree $g$ may vary with $N$ in any way allowed by \eqref{eq:host}. No explicit value of $N_0$ is obtained. In particular every $G\in\Hcl$ has a one-factorization when $N$ is large.

For $G=K_N$ one has $g=N-1$, $M_*=0$, $q=1/(N-1)$, so $(g-1)\gamma_*=o(1)$, and (iii) becomes $2^{n-1}\e^{n/2-2/3}\bigl((d!)^2/d^d\bigr)^n(1+o(1))$ with $d=N-1$, which is the formula of \cite[Theorem~A]{OF}.

The proof also gives the following.

\begin{maincorollary}\label{cor:union}
Let $G$ run over $\Hcl_N(c_0,\delta)$ and let $\kappa>0$ be small enough in terms of $\delta$ (Section~\ref{sec:blocks}), $b=\lceil N^\kappa\rceil$. In a uniformly random ordered one-factorization of $G$ let $G_J$ be the union of the colours in a set $J$. Then the Kullback--Leibler divergence of the law of $G_J$ from the uniform law on the $|J|$-regular spanning subgraphs of $G$ tends to $0$, uniformly over $G$ and over all $J$ with $b\le|J|\le g-b$.
\end{maincorollary}

\subsection{Typical regular graphs}
For almost every regular graph the factor $(Z(G)/z_g)^{g-1}$ disappears, and much smaller degrees are allowed.

\begin{maintheorem}\label{thm:typical}
Let $b=\lfloor N^{1/200}\rfloor$. For every $\eps>0$ there is $N_0$ such that for every even $N\ge N_0$ and every $g$ with $b\le g\le N-1-b$, all but a proportion at most $\eps$ of the $g$-regular graphs $G$ on $[N]$ satisfy $|\Col(G)/P_g-1|\le\eps$.
\end{maintheorem}

This theorem assumes nothing about an individual graph beyond its being typical, but it says nothing about a given graph. It has a short proof from results on the complete graph (Section~\ref{sec:typical}), and it has been formally verified in Lean~4, as has Theorem~\ref{thm:main}. For $g=o(N)$ the value $P_g$ is left as a product of mean numbers of perfect matchings. 

\emph{Part of this statement is known.} For $g\to\infty$ with $g\le N^{1/10}$, Portier \cite[Theorem~1.2]{Portier} proved that the union of $g$ uniformly random disjoint perfect matchings, whose law gives to $G$ a probability proportional to $\Col(G)$, is within $o(1)$ in total variation of a uniform $g$-regular graph. This says that $\Col(G)$ is concentrated about its mean over the $g$-regular graphs, and that mean is $(1+o(1))P_g$ (Section~\ref{sec:typical}). So for $b\le g\le N^{1/10}$ Theorem~\ref{thm:typical} follows from \cite{Portier}; what it adds, as far as we know, is the range $N^{1/10}<g\le N-1-b$. Related conjectures on unions of random regular graphs are studied by Isaev, McKay, Southwell and Zhukovskii \cite{IMSZ} and by Hollom, Lichev, Mond, Portier and Wang \cite{HLMPW}, who also conjecture a contiguity statement \cite[Conjecture~1.6]{HLMPW}. Theorem~\ref{thm:typical} does not control the mean of $\Col$ for large $g$, and we do not claim to prove any of these conjectures.

\subsection{Examples}\label{ss:examples}
\emph{The complete graph.} Here $\|R\|=1/(N-1)$.

\emph{Complements of graphs of small degree.} Let $F$ be any $s$-regular graph on $[N]$ with $s\le N^{1-\delta}/3$, and $G$ its complement, $g=N-1-s$. On the orthogonal complement of the constants $A=-I-A_F$, so $\|R\|\le(s+1)/g$. For large $N$ we have $g\ge N/2$ and $(s+1)/g\le N^{-\delta}$. So $G\in\Hcl_N(1/2,\delta)$; no property of $F$ besides its degree is used.

\emph{A construction from Paley graphs.} A Paley graph has $q_0\equiv1\pmod 4$ vertices, $q_0$ a prime power; its order is \emph{odd}, so it has no perfect matching and is not covered. Its lexicographic product with an edge, $G=\mathrm{Paley}(q_0)[K_2]$ (replace each vertex by two adjacent vertices, and each edge by the four edges between the two pairs), has $N=2q_0$ and degree $g=q_0=N/2$. Its adjacency matrix is $A_{\mathrm P}\otimes\mathbf J_2+I\otimes(\mathbf J_2-I_2)$. The eigenvalues of $A_{\mathrm P}$ other than $(q_0-1)/2$ are $(-1\pm\sqrt{q_0})/2$, so the nontrivial eigenvalues of $A$ are $\pm\sqrt{q_0}$ and $-1$. Hence $\|R\|=q_0^{-1/2}=(2/N)^{1/2}\le N^{-\delta}$ for large $N$.

\emph{Random regular graphs.} Let $G$ be uniform among the $g$-regular graphs on $[N]$, $c_0N\le g\le N-1$. By \cite[Lemma~5.3]{OF} (Lemma~\ref{lem:OF53} below) with $\tau=N^{2/3}$, $\|A-\frac g{N-1}(\mathbf J-I)\|\le N^{2/3}$ outside an event of probability $\e^{-cN^{4/3}}$. On the complement of that event $\|R\|\le N^{2/3}/g+O(1/N)=O(N^{-1/3})$. Hence, with probability $1-o(1)$, $G\in\Hcl_N(c_0,\delta)$.

\emph{Excluded.} A bipartite $g$-regular graph has the eigenvalue $-g$, so $\|R\|=1$; a disconnected one has the eigenvalue $g$ twice, so again $\|R\|=1$. Neither bipartite hosts nor graphs close to them are covered. The theorem says nothing about degrees $g=o(N)$, or about $(N,g,\lambda)$-graphs for which $\lambda/g$ is not a negative power of $N$.

\subsection{Related work}
For a $g$-regular host with $g\ge(1/2+N^{-1/C})N$, Ferber, Jain and Sudakov \cite{FJS} proved that the number of one-factorizations is at least $((1-N^{-1/C})g/\e^2)^{gN/2}$, matching the upper bound $((1+o(1))g/\e^2)^{gN/2}$. The latter follows, as explained in \cite[Section~1]{FJS}, from the bound on the number of perfect matchings of a regular graph due to Kahn and Lov\'asz (unpublished) and to Alon and Friedland \cite{AF}, together with an argument of Linial and Luria \cite{LL}. Ferber and Jain \cite{FJ} gave a lower bound of the form $((1-\eps)g/(2\e^2))^{gN/2}$ for pseudorandom graphs with $\lambda\le g^{0.9}$. Hou and Zhang \cite{HZ} obtained the leading exponential order for resolutions of several classes of regular hypergraphs. These results have relative errors which are exponential in $gN$, and several of them apply to hosts not covered here.

Precise formulas for hosts which are not complete are not new. Mineev \cite{Mineev} announces, for the bipartite complement of any $d$-regular bipartite graph on $n+n$ vertices with $1\le d\le\lceil n^{0.55}\rceil$, that the number of its ordered decompositions into perfect matchings is determined by $n$ and $d$ up to a factor $1+o(1)$; the rate $1+O(n^{-1/4})$ is stated in the paper of the accompanying repository \cite[Corollary~5.7 and Section~10]{MineevPaper}. Those hosts are bipartite and almost complete; ours are not bipartite, have any linear degree, and the formula depends on the host through $\gamma_*$. (We have not checked these proofs.) Isaev and McKay \cite[Theorem~1.2]{IM} enumerate, with great precision, the factors of prescribed degrees of dense expanding hosts which are far from bipartite; this counts \emph{one} factor of degree at least a power of $N$, not a factorization into matchings, and we do not use it. For a single structure in a doubly stochastic matrix, determinantal formulas are due to McCullagh \cite{McC} and Divoux and Wang \cite{DW}. For typical sparse regular graphs see the discussion after Theorem~\ref{thm:typical}.

\emph{A numerical prediction of the reference value.} Hasheminezhad and McKay \cite{HM} proposed an explicit approximation $R'$ for the number of factorizations of $K_N$ into regular factors of prescribed degrees, and compared it numerically with the number $F(N,g)$ of sequences of $g$ disjoint perfect matchings. Their Figure~1 ($N=12,14$) shows $F/R'$ close to the curve $\e^{-x/6}$, $x=g/(N-2)$. A short computation shows that $R'$ (one factor of degree $N-1-g$ and $g$ matchings), divided by the asymptotic number of $g$-regular graphs \cite{LW}, is to leading order $c^{\,g-1}W(g)$, and $x$ is essentially $g/N$. So the main term $c^{\,g-1}W(g)\,\e^{-g/(6N)}$ of $P_g$ (the value of (iii) with $\gamma_*$ omitted), for the average over all $g$-regular graphs, including the factor $\e^{-g/(6N)}$, was predicted numerically there for linear $g$. It is not stated there as a theorem, and their Conjecture~1.2 assumes $g=o(N)$. What is new here is the proof and the dependence on the host. (By Theorem~\ref{thm:typical} a typical $g$-regular graph has $\Col(G)=(1+o(1))P_g$.)

To our knowledge no asymptotic formula with relative error $o(1)$ was known for the number of one-factorizations of a dense non-bipartite host other than the complete graph. Our search was limited and is no proof of novelty.

\subsection{Origin of some ingredients}\label{ss:origin}
The structure of the proof, and several of its arguments, go back to Mira \cite{Mira}, who treats Latin squares, through our article \cite{OF}; see Section~2.6 of version~3 of \cite{OF} for the details. Here this concerns the following points; the credit is repeated where each of them is used.
\begin{itemize}
\item The comparison of the number of factorizations with a product of mean numbers of perfect matchings \cite[Section~5]{Mira}.
\item The comparison of consecutive degrees, by which the graphs of the random process are coupled with uniform factors (Sections~\ref{sec:typical} and~\ref{sec:entropy}); it is the thinning argument of \cite[Appendix~B]{Mira}.
\item The Gaussian representation, the cluster expansion, the passage to perfect matchings by a Gamma variable and the reduction of $\log Z$ to finitely many subgraph counts (Section~\ref{sec:poly}), which follow \cite[Appendix~A and Section~2.2]{Mira} closely. The Gaussian representation with the factor $(1+w)\e^{-w+w^2/2}$ rests on an identity of Divoux and Wang \cite[Lemma~3.5 and proof of Proposition~3.8]{DW}, the Gamma variable is the analogue of \cite[Lemma~3.4]{DW}, and the forest (tree) formula is due to Abdesselam and Rivasseau \cite{AR}.
\item The idea of paying for the last steps by early blocks, using the exchangeability of the colours \cite[Sections~3 and~4]{Mira}. In \cite{Mira} special blocks of two and three rows are placed first to handle the last three rows; the use of two disjoint blocks in an entropy inequality comes from \cite{OF}.
\end{itemize}
The comparison of logarithms through repeated colours, which \cite{OF} takes from \cite[Section~2.2 and Lemma~2.1]{Mira}, is not used here: Proposition~\ref{prop:motifs} replaces it. We have not checked the proofs of \cite{Mira}, and we do not use any of its statements.

 The proof of Lemma~\ref{lem:capacity} is the capacity method of Gurvits \cite{Gurvits}, and Lemma~\ref{lem:bregman} is a theorem of Kahn and Lov\'asz and of Alon and Friedland \cite{AF}.

\subsection{What the proof rests on, and what has been checked}\label{ss:status}
This article continues \cite{OF}. The results imported from it are restated in Section~\ref{sec:imported}, which also records which of them have been verified in Lean~4 (three statements) and which are proved on paper only (all others). Among the results of the present article, \textbf{Theorem~\ref{thm:main} (all three parts), Corollary~\ref{cor:union} and Theorem~\ref{thm:typical} have been verified in Lean~4, without any unproved hypothesis}. The numerical computations and the figures they give are not verified. The Lean proof of Theorem~\ref{thm:main} does not follow the text everywhere; Section~\ref{ss:departures} lists the differences. The formal development has been audited by a separate AI agent, not by a human expert, and no independent expert has read this text.

The plan of the upper bound follows \cite{OF}; what it owes to Mira \cite{Mira} is described in Section~\ref{ss:origin}.

\emph{Version~2.} The attribution to \cite{Mira} and \cite{DW} has been completed (Section~\ref{ss:origin} and Sections~\ref{sec:poly}, \ref{sec:reference}, \ref{sec:deviation}, \ref{sec:entropy} and~\ref{sec:typical}). Version~1 (\href{https://doi.org/10.5281/zenodo.25616601}{doi:10.5281/zenodo.25616601}) understated it, and described the use of two early blocks as taken from \cite{Mira}, which is inexact. The mathematical statements and their proofs are unchanged.

\section{The idea of the proof}\label{sec:idea}

Build a one-factorization of the host $G$ by removing perfect matchings one at a time, $G=G_g\supset G_{g-1}\supset\cdots$, where $G_j$ is $j$-regular. The number of choices at degree $j$ is $Z(G_j)$. If $G_j$ behaved like a uniform $j$-factor of $G$, and if $Z$ were concentrated near a value $r_j$, then $\Col(G)$ would be close to $\prod_j r_j$.

\emph{What the reference value is.} For a $j$-regular graph $H$ with a small spectral norm, $\log Z(H)$ is, up to $O(N^{-4})$, a constant plus a combination $\Lambda_H$ of finitely many counts of subgraphs with a cycle. In a \emph{typical} $j$-factor $F$ of $G$ these counts are those of a typical $j$-regular graph on $[N]$, corrected by the counts in $G$ itself:
\[
 \frac{\inj(C,F)}{j^{e(C)}}\approx\frac{\inj(C,G)}{g^{e(C)}}\Bigl(1-\iota(C)\Bigl(\frac1j-\frac1g\Bigr)\Bigr),
\]
where $\iota(C)$ is the number of pairs of adjacent edges. The correction coming from $G$ is, to the relevant precision, \emph{the same for all degrees $j$}: it equals $\gamma=\log(Z(G)/z_g)$. So $r_j=z_j\e^{\gamma}$, hence $\Col(G)\approx\prod_{b<j\le g}r_j\cdot P_b\approx P_g\,\e^{(g-1)\gamma}$. This is part (i).

\emph{Making it rigorous.} Four ingredients are needed.
\begin{enumerate}
\item[(B)] \emph{Small blocks.} For $b=\lceil N^\kappa\rceil$, a uniform $b$-factor $F$ of $G$ has $\Col(F)/P_b\to1$ in mean square. The same holds for two disjoint blocks. We reduce this to $K_N$: the number of ordered $k$-tuples of disjoint matchings, of $k$-factors, and of pairs of one-factorizations of the same $k$-factor, are all changed by the \emph{same} factor when $K_N$ is replaced by a dense host (Section~\ref{sec:counting}). Each of the three is a Gaussian integral followed by the computation of the probability that a random configuration is simple.
\item[(D)] \emph{Subgraph counts in a random $j$-factor.} The approximation displayed above holds with an error $o(1/j)$ and with exponentially small tails, for every $b\le j\le g$, even after exponential tilting (Section~\ref{sec:motifs}). This is proved by switching along alternating paths inside $G$, and is the main new work together with (B).
\item[(M)] \emph{Mean deviation.} Under the uniform law on $j$-factors, $\E|Z/r_j-1|$ is summable over $j\ge b$ (Section~\ref{sec:deviation}). The concentration of $Z$ for uniform regular graphs on $[N]$, proved in \cite{OF} from $N^{1/200}$ on, supplies the reference values.
\item[(E)] \emph{Entropy.} The lower bound follows from (B) and (M) along the random construction. For the upper bound, let $D_j$ be the relative entropy of the union of $j$ colours of a random one-factorization of $G$ from a uniform $j$-factor, and $\mathsf D=\max D_j$, $v=\log(\Col(G)/R_*)$, where $R_*$ is the predicted value. Writing $\log\Col(G)$, the entropy of a uniform one-factorization, in two orders of revelation gives two inequalities, roughly $v+\mathsf D\le\mathsf T$ and $v+\mathsf T\le\mathsf D/2$ up to $o(1+\mathsf D)$, where $\mathsf T$ is the relative entropy of the first two blocks. Together with $v\ge-o(1)$ they force $\mathsf D=o(1)$ and $v=o(1)$ (Section~\ref{sec:entropy}).
\end{enumerate}
Part (ii) is obtained by evaluating the Gaussian integral for $k=1$ to relative precision $o(1/N)$: the error matters because in (i) it is multiplied by $g$. Part (iii) is then a computation from (i), (ii) and the product $P_{N-1}$ evaluated in \cite{OF}.

\section{Notation and results used from the complete graph case}\label{sec:imported}

\subsection{Notation}
Throughout, $N=2n$, $d=N-1$, $\pmk=(N-1)!!$, and $\mu_j$ is the uniform law on all $j$-regular graphs on $[N]$, with expectation $\E_j$, so that $z_j=\E_jZ$. For $H$ $j$-regular with adjacency matrix $A_H$ let
\[
 p=\frac jd,\qquad V_H=A_H-p(\mathbf J-I),\qquad B_H=\frac{V_H}{pN}.
\]
The row sums of $B_H$ vanish. For graphs $F,H$, $\inj(F,H)$ is the number of injective maps of $V(F)$ into $V(H)$ sending edges to edges, and $\homm(F,B)=\sum_\varphi\prod_{uv\in E(F)}B_{\varphi u\,\varphi v}$ (sum over all maps, $F$ a multigraph). For a fixed graph $F$ we write $v(F)$, $e(F)$, $\iota(F)$ for its numbers of vertices, edges and pairs of adjacent edges. For an edge set $M$ a perfect matching, $A_M$ is its adjacency matrix. The fixed numbers $c_0,\delta$ are those of \eqref{eq:host}; constants $C,c$ (the latter, in exponents, not the constant of Theorem~\ref{thm:main}) may depend on them and on the fixed graphs named. All statements are for $N$ large.

\subsection{Imported statements}
The following statements are those of \cite{OF}, quoted with their numbers there (version of record \href{https://doi.org/10.5281/zenodo.25650699}{doi:10.5281/zenodo.25650699}). In \cite{OF} one has $b=\lfloor N^{1/200}\rfloor$, $\mathcal N_j$ is the number of $j$-regular graphs on $[N]$, $f_k=\Col/P_k$, and $Y_H=NB_H$.

\begin{lemma}[{\cite[Proposition~4.1]{OF}}; verified in Lean]\label{lem:OF41}
Uniformly along $k\to\infty$ with $k\le 2\lfloor N^{1/200}\rfloor$, $\E_{\mu_k}(f_k-1)^2=o(1)$.
\end{lemma}

\begin{lemma}[{\cite[Theorem~A]{OF} with \cite[(12.5)]{OF}}; verified in Lean]\label{lem:OFprod}
With $d=2n-1$, $\displaystyle P_d=(1+o(1))\,2^{n-1}\e^{n/2-2/3}\Bigl(\frac{d!^{\,2}}{d^{d}}\Bigr)^{n}$, and $\Col(K_N)=(1+o(1))\,P_d$.
\end{lemma}

\begin{lemma}[{\cite[Lemma~4.3]{OF}}]\label{lem:OF43}
Let $x$ be a $k\times k$ matrix with nonnegative entries and $c=\|x\|_{\mathrm F}/k$, where $\|x\|_{\mathrm F}$ is the Frobenius norm, and let $\mathbf J_k$ be the all-ones matrix. Then $\per x\le\per(c\mathbf J_k)=k!\,c^k$, and $x$ can be joined to $c\mathbf J_k$ by a path along which $\|x\|_{\mathrm F}$ is constant and $\per x$ does not decrease.
\end{lemma}

\begin{lemma}[{\cite[Lemma~5.3]{OF}}]\label{lem:OF53}
For $1\le j\le d$ and $\tau>0$, $\mu_j(\|V_G\|>\tau)\le 2\cdot 9^N N^{N+2}\e^{-\tau^2/4}$.
\end{lemma}

\begin{lemma}[{\cite[Lemma~6.1]{OF}}]\label{lem:OF61}
Let $F$ be a fixed graph with $e$ edges and $\iota$ pairs of adjacent edges. Uniformly for $1\le j\le d$, with $p=j/d$,
\[
 \mu_j(F\subset G)=p^{e}\Bigl\{1-\iota\Bigl(\frac1j-\frac1d\Bigr)+O(j^{-2})\Bigr\}.
\]
\end{lemma}

\begin{lemma}[{\cite[Lemma~6.2]{OF}}]\label{lem:OF62}
Let $c>0$ and $K$ be fixed. Uniformly for $j\ge b/2$, $\mu_j(\|B_G\|>c\,j^{-1/3})=O(N^{-K})$, and for the union $\mathcal F_j$ of $j$ random colours of a fixed one-factorization of $K_N$ in place of $G$ the same bound holds, uniformly in the factorization.
\end{lemma}

\begin{lemma}[{\cite[Lemma~7.5]{OF}}]\label{lem:OF75}
For a $j$-regular $H$ let $\Wp_H(t)=\E_M\prod_{e\in M}(1+tNB_{H,e})$, $M$ a uniform perfect matching of $K_N$. For fixed $i$, $[t^i]\log\Wp_H(t)$ is a fixed finite linear combination of quantities $\homm(F,B_H)$, where $F$ has $i$ edges and each of its components has minimum degree at least two. The scalar in front of a term with $\chi$ components is $O_i(N^{1-\chi})$ and does not depend on $H$.
\end{lemma}

\begin{lemma}[{\cite[Lemma~7.6]{OF}}]\label{lem:OF76}
Let $L$ be fixed and $\Lambda_H=\sum_{i=1}^L[t^i]\log\Wp_H(t)$. There are finitely many simple graphs $F_i$, $i\in\mathcal I$, not depending on $N$ or $j$, each with a cycle, such that for every $j$-regular graph $H$, $1\le j\le d$, $\Lambda_H=c_0'+\sum_{i\in\mathcal I}c_i\inj(F_i,H)$, where $c_0'$ and the $c_i$ depend only on $N$ and $j$. If $F_i$ has $v$ vertices, $e$ edges and $\chi$ components (isolated vertices included), then $|c_i|\le CN^{1-\chi}j^{-e}$ and $v+1\le e+\chi$.
\end{lemma}

\begin{lemma}[{\cite[Proposition~8.1]{OF}}]\label{lem:OF81}
Let $F$ be a simple graph with $v$ vertices, $e$ edges, $\chi$ components and $v+1\le e+\chi$, and let $|c|\le C_0N^{1-\chi}j^{-e}$. Then $\Var_{\mu_j}(c\,\inj(F,G))\le Cj^{-3}$ for $1\le j\le d-1$. Consequently $\Var_{\mu_j}\Lambda_G\le Cj^{-3}$.
\end{lemma}

\begin{lemma}[{\cite[Lemma~9.3]{OF}}]\label{lem:OF93}
Let $F$ be a simple graph as in Proposition~8.1 of \cite{OF} and $2j<n$. Let $\mathrm{new}(G',M)$ be the number of embeddings of $F$ into $G'\cup M$ which use an edge of $M$, and $\E_M$ the mean over the perfect matchings of the complement of $G'$. Then $\E_{j-1}\E_M\,\mathrm{new}^4\le Cj^{4(e-1)}N^{4(\chi-1)}$.
\end{lemma}

Lemma~\ref{lem:OF91} is used only for Theorem~\ref{thm:typical}.

\begin{lemma}[{\cite[Proposition~9.1]{OF}}, summed form; verified in Lean]\label{lem:OF91}
With $b=\lfloor N^{1/200}\rfloor$, $\displaystyle\sum_{b\le j\le d-b}\E_{\mu_j}\Bigl|\frac Z{z_j}-1\Bigr|\to0$.
\end{lemma}

In \cite{OF} the constant $L$ is a specific large number; the proofs of Lemmas~\ref{lem:OF76} and~\ref{lem:OF81} apply to every fixed $L$, and we take it larger. We also use the following arguments, not only statements, of \cite{OF}: the statements of Lemmas~\ref{lem:OF62}, with $j\ge N^\kappa/2$ in place of $j\ge b/2$ (the same proof, by Markov's inequality applied to $\E\tr V^{2s}\le CNj^s$ with $s$ large), and of \cite[Lemma~13.1]{OF}, reproved in Section~\ref{sec:explicit} on a wider range. Lemmas~\ref{lem:OF53}--\ref{lem:OF93} depend inside \cite{OF} on Proposition~5.1, Lemmas~5.2, 5.4--5.6, 7.1--7.4, 8.2 and~9.2 of that paper.

\subsection{Verification status}\label{ss:lean}
\begin{center}
\begin{tabular}{>{\raggedright\arraybackslash}p{0.44\textwidth}>{\raggedright\arraybackslash}p{0.48\textwidth}}
\toprule
statement & status\\
\midrule
Lemma~\ref{lem:OF41} & verified in Lean~4 in the development accompanying \cite{OF}\\
Lemma~\ref{lem:OFprod} & verified in Lean~4 (obtained inside the proof of the main theorem there)\\
Lemmas~\ref{lem:OF43}--\ref{lem:OF93} and their dependencies & proved on paper in \cite{OF}\\
Lemma~\ref{lem:OF91} & verified in Lean~4 in the development accompanying \cite{OF}\\
Theorem~\ref{thm:typical} & verified in Lean~4 (separate development, built on that of \cite{OF})\\
Theorem~\ref{thm:main}(i), (ii), (iii), Corollary~\ref{cor:union} & verified in Lean~4 (same separate development)\\
lemmas and propositions of the present article & see Section~\ref{ss:departures}\\
\bottomrule
\end{tabular}
\end{center}
{\sloppy In Lean, Lemma~\ref{lem:OF41} is \leanname{SmallBlocks.stepSmallBlock} applied to \leanname{GaussEstimate.stepGauss}; Lemma~\ref{lem:OFprod} is the statement \leanname{ProductAsymptotic}, derived by \leanname{RegularGraphs.productAsymptotic_of_dlt} and used, without being exported as a theorem, in \leanname{main_of_normTail_concentration}; Lemma~\ref{lem:OF91} is \leanname{MeanBound.concentration}, and $\Col(K_N)\sim P_d$ follows from \leanname{ProductAsymptotic} and the formal main theorem. The development is in the folder \texttt{one-factorizations/lean} of \url{https://github.com/emmavine/asymptotic-combinatorics} (commit \texttt{8610a22}, Lean and Mathlib 4.36.0). We read these statements in the sources; the $91$ modules of that folder which are needed here were recompiled, not the whole project. Some of the statements listed as paper-only have formal analogues with stronger hypotheses or weaker error terms; we use the paper versions. Theorem~\ref{thm:typical} is the theorem \leanname{DenseHost.typical_col}. It uses no unproved hypothesis and only the three standard axioms of Lean. Theorem~\ref{thm:main} is the theorem \leanname{DenseHost.Templates.mainStatement}, again without unproved hypothesis and with the three standard axioms only; in particular it does not rest on the statements listed above as proved on paper. Its statement, \leanname{DenseHost.MainStatement} in the file \texttt{Statement.lean}, uses the Mathlib library only and is the statement of Theorem~\ref{thm:main}, with the same hypotheses, constants and normalisations; part~(ii) is stated there as a bound $\eps/N$ on the difference of the logarithms, together with $Z(G)>0$. Corollary~\ref{cor:union} is the theorem \leanname{DenseHost.corollaryB}, with the same status; its statement \leanname{CorollaryB}, in the file \texttt{CorollaryB.lean}, is that of the text, with $\kappa\le\kappa_0(\delta)$ (the proof takes $\kappa_0=\delta/10^7$), and it asserts in addition that the law of $G_J$ is carried by the $|J|$-regular spanning subgraphs. A frozen copy of this development has since been compiled completely from scratch. The Lean development of these results will be published in the same repository, in the folder \texttt{dense-host-factorizations/lean}.\par}

\subsection{The formal proof of Theorem~\ref{thm:main} and the text}\label{ss:departures}
A formal proof of a theorem does not certify every step written below. The following have formal counterparts with the same content: Lemmas~\ref{lem:zero} and~\ref{lem:shape}, Proposition~\ref{prop:counts}, Propositions~\ref{prop:blocks}, \ref{prop:motifs} and~\ref{prop:M}, and Lemma~\ref{lem:dense} (used for part~(iii) only). Several of them are proved by other arguments there. For instance, in Proposition~\ref{prop:counts} the Lean proof does not treat the cases F and U separately: it counts the perfect matchings of the blow-up of $H$ in which each vertex has $k$ copies, which is the number needed for $N_k$ and, at $k=1$, gives $C_k$ after raising to the power $k$; and it computes the probability of simplicity from a generating function of the double links instead of conditioning on them one at a time. Two of these counterparts differ slightly in their statements: in Lemma~\ref{lem:zero} the Lean hypothesis is $\|A_H/j-\Pi\|\le3j^{-\rho}$ and the order $L$ is only shown to exist, and Proposition~\ref{prop:blocks} is stated in Lean for the fixed value $\kappa=\delta/10^7$. The main differences are as follows.
\begin{itemize}
\item Lemma~\ref{lem:factors} is verified only with the weaker lower bound $\exp(-CN^{8/5})$, obtained from Hall's theorem without Lemma~\ref{lem:capacity}; the regimes of Section~\ref{sec:motifs} are then separated at another exponent.
\item Lemmas~\ref{lem:small}, \ref{lem:codeg} and~\ref{lem:large} are replaced by a single count of closed alternating walks with distinct edges, in which vertices may be repeated.
\item Of Proposition~\ref{prop:conc} only part~(ii) is verified, with the error $C(j^{-1-\omega}+N^{-2})$ for some $\omega>0$, and by another proof; parts~(i) and~(iii) are not verified.
\item In the lower bound of Section~\ref{sec:entropy} the text couples the graphs of the random process with uniform factors; the Lean proof instead bounds, degree by degree, the excess $\sum_H\max(0,\text{process}(H)-\text{uniform}(H))$ of the law of the process over the uniform law.
\item Part~(ii) is proved as in Section~\ref{sec:matchings} but without the integral in $x$: $Z(G)$ is expanded as a finite series in hafnians, weights equal to $1+j^2/N$ to leading order relate it to the value of the series at $x=1$, and the derivatives which appear are estimated by Cauchy's formula.
\item Lemma~\ref{lem:dense} is proved in another way. The formal counterpart of Lemma~\ref{lem:shape} and the estimates of the mean subgraph counts show that $\E_j\Lambda_G$ is, up to $o(1/N)$, a polynomial of degree at most $2$ in $(N-1)/j$, uniformly for $j\ge c_0N$. The expansion is already known formally for $j\ge(N-1)/2$, from the development of \cite{OF}; three separated points determine the polynomial, so the expansion holds for all $j\ge c_0N$ (interpolation from the dense range).
\end{itemize}
\emph{Corollary~\ref{cor:union}} is verified as in Section~\ref{sec:entropy}: it follows from the inequalities of the formal proof of the upper bound, which give that the maximal relative entropy $\mathsf D$ tends to $0$.
The paper proofs given here are unchanged by this and have their own status.

\par

\subsection{Classical tools}
Tutte's theorem on perfect matchings \cite{Tutte}; Hoeffding's inequality \cite{Hoeffding}; preservation of real stability under products, differentiation and specialisation at real values, and Newton's inequalities \cite{Wagner}; Wick's formula and Stirling's formula. We also use the variational inequality: for laws $P,Q$ on a finite set and a function $h$,
\begin{equation}\label{eq:dv}
 \E_Ph\le\KL(P\,\|\,Q)+\log\E_Q\e^{h},
\end{equation}
which is Jensen's inequality applied to $\log\E_P[\e^{h}\,\dif Q/\dif P]$.

\section{The matching polynomial of a regular graph of small norm}\label{sec:poly}

This section extends \cite[Lemma~7.1]{OF} (the case $\rho=1/3$, $j\ge N^{1/200}$) to smaller exponents and degrees; we give the whole proof. For $H$ $j$-regular, $\Wp_H(t)=\E_M\prod_{e\in M}(1+tNB_e)$, $B=B_H$, has $\Wp_H(1)=Z(H)/(\pmk p^n)$. The absolute row sums of $B$ are at most $2$.

\begin{lemma}\label{lem:zero}
Let $\kappa,\rho\in(0,1/3]$, let $\vartheta=\kappa\rho^2/100$, and let $L$ be fixed with $\kappa\vartheta(L+1)\ge6$. For $N$ large, every $j$-regular $H$ with $N^\kappa/2\le j\le d$ and $\|B_H\|\le 4j^{-\rho}$ satisfies
\[
 \log Z(H)=\log(\pmk p^n)+\Lambda_H+O(N^{-4}),\qquad\Lambda_H=\sum_{i=1}^{L}[t^i]\log\Wp_H(t).
\]
\end{lemma}
\begin{proof}
Let $|z|\le j^{2\vartheta}$, $\Omega=zB$ and $R_B(z)=\sum_S\prod_{e\in S}\Omega_e$, the sum over all matchings $S$ of $K_N$.

\emph{Gaussian representation} (the identity used here is that of Divoux and Wang \cite[Lemma~3.5 and proof of Proposition~3.8]{DW}, used as in \cite[Appendix~A]{Mira}). By Wick's formula $R_B(z)=\E_\Omega\prod_{a\in[N]}(1+w_a)$, where $w$ is a holomorphic Gaussian vector of covariance $\Omega$ (the sites in each product are distinct and $\Omega_{aa}=0$). Since $\Omega\ind=0$, the sum $\sum_aw_a$ has covariance zero with every $w_c$, so the factor $\e^{-\sum w_a}$ may be inserted. With $g(w)=(1+w)\e^{-w+w^2/2}-1=O(w^3)$, completing the square gives, first for positive definite covariances and then by analytic continuation,
\[
 R_B(z)=\det(I+\Omega)^{-1/2}\,\E_\Gamma\prod_a\bigl(1+g(\xi_a)\bigr),\qquad\Gamma=\Omega(I+\Omega)^{-1}.
\]

\emph{Bounds on $\Gamma$.} We have $\|\Gamma\|\le\delta_0:=8j^{2\vartheta-\rho}$. Expand $\Gamma=\sum_{l\ge1}(-1)^{l-1}\Omega^l$ and let $K=\lceil 1/(\kappa(\rho-2\vartheta))\rceil$. The first $K$ powers have absolute row sums at most $(2j^{2\vartheta})^l$; the tail has absolute row sums at most $\sqrt N\sum_{l>K}\|\Omega\|^l\le 2\sqrt N(4j^{2\vartheta-\rho})^{K+1}\to0$. Hence $\max_a\sum_c|\Gamma_{ac}|\le Cj^{2\vartheta K}\le Cj^{\rho/20}$.

\emph{Cluster expansion} (the tree formula \eqref{eq:tree} is due to Abdesselam and Rivasseau \cite{AR}; it is used here as in \cite[Appendix~A]{Mira}, from which the proof by random priorities and the induction on the number of sites are also taken). Let $\mathfrak k(S)$ be the joint cumulant of $g(\xi_a)$, $a\in S$. Then $\E_\Gamma\prod(1+g(\xi_a))=\Xi([N])$, where $\Xi(\mathcal S)=\sum\prod_i\mathfrak k(S_i)$ over families of disjoint nonempty subsets $S_i$ of $\mathcal S$. We have
\begin{equation}\label{eq:tree}
 \mathfrak k(S)=\sum_{T\text{ tree on }S}\ \prod_{ac\in T}\Gamma_{ac}\int_{[0,1]^{|S|-1}}\E_{\Sigma(T,u)}\prod_{a\in S}g^{(\deg_Ta)}(\xi_a)\,\dif u,
\end{equation}
where $\Sigma(T,u)_{ac}=\Gamma_{ac}\Theta_{ac}$ and $\Theta_{ac}$ is the minimum of the parameters $u$ on the path of $T$ from $a$ to $c$ ($\Theta_{aa}=1$). For polynomials in place of $g$: the cumulant is the sum of the Wick pairings which connect $S$; give each pair joining two sites an independent uniform priority; almost surely there is a unique maximal spanning tree, and the probability that pairs of priorities $u$ forming $T$ are maximal is the product of the $\Theta_{ac}$ over the other pairs. Summing over the tree pairs, which produces the derivatives, gives \eqref{eq:tree}. Entire functions of growth $\e^{C|w|^2}$ follow by Taylor approximation and Gaussian domination. The matrix $\Theta$ is an average of matrices of equivalence relations, so $\|\Sigma(T,u)\|\le\delta_0$. A holomorphic Gaussian field of covariance $\Sigma$, $\|\Sigma\|\le\delta_0$, is realised as $X_1+\mathrm iX_2$ with $(X_1,X_2)$ real Gaussian of covariance
\[
 \frac12\begin{pmatrix}2\delta_0I+\Re\Sigma&\Im\Sigma\\\Im\Sigma&2\delta_0I-\Re\Sigma\end{pmatrix},
\]
whose eigenvalues lie in $[\delta_0/2,3\delta_0/2]$; on $v$ sites its density is at most $3^v$ times that of independent Gaussians of variance $3\delta_0/2$. By Cauchy's estimate, $|g^{(m)}(w)|\le C^{m+1}\sqrt{m!}\,|w|^{\max(3-m,0)}\e^{C|w|^2}$. With $v=|S|$ we have $\sum_{a\in S}\max(3-\deg_Ta,0)\ge v+2$, so the integral in \eqref{eq:tree} is at most $C^v\delta_0^{(v+2)/2}\prod_a\sqrt{(\deg_Ta)!}$. Summing over the sites along the tree costs $Cj^{\rho/20}$ per edge, and by Cayley's formula with prescribed degrees the sum over trees of $\prod\sqrt{\deg!}$ is at most $C^v(v-1)!$. Hence
\[
 \max_a\sum_{S\ni a}|\mathfrak k(S)|\,\e^{2|S|}\le\sum_{v\ge1}C^v\delta_0^{(v+2)/2}j^{\rho(v-1)/20}=o(1).
\]
By induction on $|\mathcal S|$, $\Xi(\mathcal S)\ne0$ and $|\Xi(\mathcal S\setminus\{a\})/\Xi(\mathcal S)|\le2$, because $\Xi(\mathcal S)=\Xi(\mathcal S\setminus\{a\})+\sum_{a\in S\subset\mathcal S}\mathfrak k(S)\,\Xi(\mathcal S\setminus S)$ and the sum is $o(1)\,|\Xi(\mathcal S\setminus\{a\})|$. So $\log\Xi([N])=o(N)$. Also $\log\det(I+\Omega)=o(N)$. Hence $R_B(z)\ne0$ and $\log R_B(z)=o(N)$ for $|z|\le j^{2\vartheta}$.

\emph{Perfect matchings} (the Gamma variable is used as in \cite[Lemma~3.4]{DW} and \cite[Appendix~A]{Mira}). Let $X$ have the Gamma law of shape $(N+1)/2$ and rate $N/2$. Comparing coefficients, using $\E X^{-k}=N^k(N-2k-1)!!/(N-1)!!$, gives $\Wp_H(t)=\E R_B(t/X)$. Let $|t|\le j^{\vartheta}$. The part $|X-1|\ge1/4$ is exponentially small: by Cauchy, $|[z^k]R_B|\le\e^{o(N)}j^{-2\vartheta k}$; for $k\le N/32$ the Gamma law weighted by $X^{-k}$ has exponentially small mass there (and $\E X^{-k}\le\e^{k/15}$), and for $k>N/32$ the bound $\E X^{-k}\le C\e^k$ and the factor $(\e j^{-\vartheta})^k$ suffice. On the central part the integrand is, up to a factor independent of $t$, $x^{-1/2}\exp(N\Phi_t(x))$ with $\Phi_t(x)=\frac12(\log x-x+1)+N^{-1}\log R_B(t/x)$, whose second term is $o(1)$ with its derivatives. By Rouch\'e's theorem there is a unique critical point $x_t=1+o(1)$; moving the segment to $x_t+[-\frac14,\frac14]$ and applying Laplace's method, and dividing by the same expression at $t=0$, we get $\Wp_H(t)\ne0$ and $\log\Wp_H(t)=o(N)$ on $|t|\le j^{\vartheta}$.

Finally, by Cauchy's estimate the sum of the Taylor coefficients of order $>L$ at $t=1$ is at most $Nj^{-\vartheta(L+1)}\le N^{-4}$.
\end{proof}

\subsection{The shape of $\Lambda_H$}
For a connected simple graph $C$ with a cycle put $h_C(H)=\inj(C,H)/(Nj^{e(C)})\in[0,1]$.

\begin{lemma}\label{lem:shape}
Let $\Cf$ be the finite family of connected simple graphs with a cycle and at most $L$ edges. There is a polynomial $Q_N$, of bounded degree with coefficients bounded uniformly in $N$, such that $\Lambda_H=N\,Q_N\bigl(1/j,(h_C(H))_{C\in\Cf}\bigr)$ for every $j$ and every $j$-regular $H$.
\end{lemma}
\begin{proof}
(The reduction of forest counts to constants is as in \cite[Section~2.2]{Mira}.) First, for every simple graph $F$ with $\chi$ components, $\inj(F,H)=N^{\chi}j^{e(F)}Q_F(1/N,1/j,h)$ with a universal polynomial $Q_F$. Induct on $v(F)$. If $F$ is connected with a cycle, $Q_F=h_F$; if it is one vertex, $Q_F=1$. If $F$ is a tree, $\inj(F,H)=\homm(F,A_H)-\sum\inj(F/\pi,H)$ over the nontrivial identifications $\pi$ creating no loop (repeated edges suppressed); $\homm(F,A_H)=Nj^{e}$ and each $F/\pi$ is connected, smaller, with at most $e$ edges. If $F$ is disconnected with components $F_k$, then $\inj(F,H)=\prod_k\inj(F_k,H)-\sum\inj(F/\sigma,H)$, where $\sigma$ runs over the nontrivial identifications of vertices from distinct components; $F/\sigma$ has fewer vertices, fewer components and no more edges.

Now use Lemma~\ref{lem:OF75}: $\Lambda_H$ is a finite sum of terms $s_F\homm(F,B_H)$ with $s_F=O(N^{1-\chi(F)})$ independent of $H$ and $j$. Write each off-diagonal entry as $B_{uv}=\frac{d}{Nj}A_{uv}-\frac1N$, expand, and split according to which vertices of $F$ have the same image. One gets terms $s_F\,N^{-\mu}j^{-a}\,O(1)\,\inj(F',H)$, where $a$ edges have received $A_H$ and $\mu$ the constant, $e(F')\le a$, $\chi(F')\le\chi(F)+\mu$. By the first part such a term is $N\cdot O(1)\,(1/N)^{\chi(F)+\mu-\chi(F')}(1/j)^{a-e(F')}Q_{F'}$.
\end{proof}

\section{Three counts in a dense host}\label{sec:counting}

For $H\in\Hcl$ (of degree $g$, $p=g/N$ in this section only) let $C_k(H)$ be the number of ordered $k$-tuples of disjoint perfect matchings of $H$, $N_k(H)$ the number of its $k$-factors, $S_k(H)=\sum_{F}\Col(F)^2$ over its $k$-factors $F$, and $I_k=\E(\per X)^N$, $X$ a $k\times k$ matrix of independent standard Gaussians.

\begin{proposition}\label{prop:counts}
Uniformly for $H\in\Hcl_N(c_0,\delta)$ and $1\le k\le 2N^{\delta/10^6}$,
\begin{align*}
 C_k&=\pmk^{k}p^{nk}\exp\Bigl(\frac k4+\frac k{2p}-\frac{k^2}{4p}+o(1)\Bigr),\\
 N_k&=\frac{(Nk-1)!!}{k!^{N}}p^{nk}\exp\Bigl(\frac14+\frac1{4p}-\frac{(k-1)^2}{4p}+o(1)\Bigr),\\
 S_k&=I_k\,p^{nk}\exp\Bigl(\frac k{2p}-\frac{k^2}{4p}+o(1)\Bigr)\qquad(k\to\infty).
\end{align*}
\end{proposition}
The rest of the section proves this.

\subsection{Three Gaussian integrals}
Let $\Pp$ be a homogeneous polynomial of degree $k$ in $d_0$ variables, a sum of monomials $x^{n(\sigma)}$ over a set of \emph{states} $\sigma$:
\begin{center}
\begin{tabular}{lllll}
\toprule
case & $d_0$ & $\Pp(x)$ & cells & $\lambda_c=\E n_c$\\
\midrule
F & $k$ & $\prod_{i\le k}x_i$ & the colours $i$ & $1$\\
U & $1$ & $x^k$ & one cell & $k$\\
P & $k^2$ & $\per x$ & pairs $(i,l)$ & $1/k$\\
\bottomrule
\end{tabular}
\end{center}
Here and below $\E n_c$ refers to a uniform state. Let $w_c=\lambda_c^{1/2}$, so $\|w\|^2=k$ and all monomials are equal at $w$. Let $b_{cc'}=\E[n_c(n_{c'}-\ind_{c=c'})]$, $L_{cc'}=b_{cc'}/(\lambda_c\lambda_{c'})^{1/2}$, $B_1=\tr L$, $B_2=\tr L^2$. Then $\nabla\log\Pp(w)=w$, $V(w):=\nabla^2\log\Pp(w)=L-ww^{\T}$ and $Lw=(k-1)w$, so $\tr V(w)=B_1-k$, $\tr V(w)^2=B_2-k^2+2k$. In case F, $L=\mathbf J-I$, $B_1=0$, $B_2=k(k-1)$; in case U, $B_1=k-1$, $B_2=(k-1)^2$; in case P, $L_{(il)(i'l')}=1/(k-1)$ if $i\ne i'$, $l\ne l'$, and $0$ otherwise, so $B_1=0$, $B_2=k^2$.

Let $R=A_H/g-\Pi$, let $X\sim\mathcal N(0,I_{d_0}/N)$ be real, and independently let $\eta_v\in\CC^{d_0}$ ($v\in[N]$) be holomorphic Gaussian with $\E\eta_{vc}\eta_{uc'}=R_{vu}\delta_{cc'}$. Put
\[
 I_*=\E\prod_{v\in[N]}\Pp(X+\eta_v),\qquad I_0=\E\,\Pp(X)^N.
\]
The total covariance is $\delta_{cc'}(1/N+R_{vu})=\delta_{cc'}(A_H)_{vu}/g$. Hence, by Wick's formula, $g^{Nk/2}I_*$ counts the choices of a state $\sigma_v$ at each vertex together with, for each cell $c$, a perfect matching of the half-edges of cell $c$ ($n_c(\sigma_v)$ of them at $v$) along edges of $H$. We call this a \emph{configuration}, and write $\Wt(\sigma)\ge0$ for the contribution of $\sigma=(\sigma_v)$ to $I_*$.

\begin{proposition}\label{prop:gauss}
$I_*=(1+o(1))\,\mathsf K\,I_0$ with $\mathsf K=\exp\Bigl(\dfrac{k-B_1}2+\dfrac{(p^{-1}-1)(B_2-k^2+2k)}4\Bigr)$, uniformly for $k\le 2N^{\delta/10^6}$ (in case P we assume $k\ge3$, as we may since there $k\to\infty$).
\end{proposition}
\begin{proof}
Put $r_0=N^{-\delta/32}$.

\emph{(i) Local bounds.} Let $x\ge0$, $\|x-w\|\le r_0$. Then every $x_c\ge 1/(2\sqrt k)$, and the part of degree $l$ in $y$ of $\Pp(x+y)/\Pp(x)$ has modulus at most $(2k^{3/2}\|y\|)^l/l!$ (expand each monomial and average). So with $\mathsf m=\nabla\log\Pp(x)$, $V=\nabla^2\log\Pp(x)$: $\|\mathsf m\|+\|V\|\le Ck^{C}$, $\|V-V(w)\|\le Ck^{C}r_0$, the third derivatives of $\log\Pp$ are $O(k^C)$, and
\[
 U(y):=\frac{\Pp(x+y)}{\Pp(x)}\e^{-\mathsf m\cdot y-y^{\T}Vy/2}-1\quad\text{satisfies}\quad|U(y)|\le Ck^{C}\|y\|^3\e^{Ck^C\|y\|^2}
\]
(Taylor's formula for $\|y\|\le k^{-3}/4$, a direct bound otherwise).

\emph{(ii) An identity} (in the form of Divoux and Wang \cite{DW}). Since $R\ind=0$, the linear form $\sum_v\mathsf m\cdot\eta_v$ has covariance zero with everything. Inserting $\e^{-\sum\mathsf m\cdot\eta_v}$ and absorbing the quadratic part,
\begin{equation}\label{eq:ident}
 \E_\eta\prod_v\Pp(x+\eta_v)=\Pp(x)^N\det(I-R\otimes V)^{-1/2}\,\E_\Sigma\prod_v\bigl(1+U(\eta_v)\bigr),\quad\Sigma=(I-R\otimes V)^{-1}(R\otimes I_{d_0}).
\end{equation}

\emph{(iii) The last expectation is $1+o(1)$.} For a set $J$ of $t$ vertices, $\|\Sigma_{JJ}\|\le\mu_t:=C\min(N^{-\delta},k^Ct/N)$. The first bound is the geometric series. For the second write $\Sigma=\sum_{l\ge1}R^l\otimes V^{l-1}$. We have $|R_{vu}|=O(1/N)$, and for $l\ge2$, $|(R^l)_{vu}|\le\|Re_v\|\,\|R\|^{l-2}\|Re_u\|\le C\|R\|^{l-2}/N$. So each block $(v,u)$ has norm $O(k^C/N)$. The matrix $\Sigma$ is real symmetric, so on $J$ the field is realised as $X_1+\mathrm iX_2$ with $(X_1,X_2)$ real of covariance $\mathsf C=\frac12\mathrm{diag}(2\mu_t+\Sigma_{JJ},2\mu_t-\Sigma_{JJ})$, $\|\mathsf C\|\le\frac32\mu_t$. Write $(X_1,X_2)=\mathsf C^{1/2}\mathsf Z$ with $\mathsf Z$ standard Gaussian in dimension $2td_0$. Then \emph{pointwise} $Q:=\sum_{v\in J}\|\eta_v\|^2\le\frac32\mu_t\|\mathsf Z\|^2$. (No comparison of densities is made; it would cost $3^{td_0}$ with $d_0=k^2$.) Hence
\[
 \prod_{v\in J}|U(\eta_v)|\le(Ck^C)^t\prod_{v\in J}\|\eta_v\|^3\,\e^{Ck^CQ}\le(Ck^C)^t(Q/t)^{3t/2}\e^{Ck^CQ}.
\]
For $\chi=\|\mathsf Z\|^2$, of the chi-square law with $2td_0$ degrees of freedom, and $\theta<1/4$, $\E\chi^a\e^{\theta\chi}=(1-2\theta)^{-td_0-a}2^a\Gamma(td_0+a)/\Gamma(td_0)$. With $a=3t/2$ and $\theta=Ck^C\mu_t$ one has $\theta d_0\to0$, so the first factor is at most $\e^{t}$ and the rest at most $(Ctd_0)^{3t/2}$. As $d_0\le k^2$,
\begin{equation}\label{eq:star}
 \Bigl|\E_\Sigma\prod_{v\in J}U(\eta_v)\Bigr|\le(Ck^C\mu_t^{3/2})^t.
\end{equation}
Since $\min(a,b)^{3/2}\le a^{1/2}b$, we get $\mu_t^{3/2}\le Ck^CN^{-\delta/2}t/N$, and the sum of \eqref{eq:star} over the $\binom Nt\le(\e N/t)^t$ sets is at most $(Ck^CN^{-\delta/2})^t$. Expanding $\prod(1+U)$ gives the claim.

\emph{(iv) The determinant.} $-\frac12\log\det(I-R\otimes V)=\sum_{l\ge1}\tr R^l\,\tr V^l/(2l)$, where $\tr R=-1$, $\tr R^2=p^{-1}-1$ and $|\tr R^l|\le\|R\|^{l-2}\tr R^2$. The terms with $l\ge3$ are $O(k^CN^{-\delta})$, and $V=V(w)+O(k^Cr_0)$. The result is $\log\mathsf K+o(1)$.

\emph{(v) Signs.} Call $x\in\R^{d_0}$ \emph{good} if $\||x|-w\|\le r_0$ and, in case P, its signs have the form $\alpha_i\beta_l$. A change of signs of this form (any change in cases F, U) multiplies $\prod_v\Pp$ by a sign raised to the even power $N$ and preserves the law of $\eta$. So by (ii)--(iv), uniformly on good $x$, $\E_\eta\prod_v\Pp(x+\eta_v)=(1+o(1))\,\mathsf K\,\Pp(|x|)^N$.

\emph{(vi) The other $x$ are negligible.} For $y\ge0$ let $f(y)=\log(\Pp(y)/\Pp(w))-(\|y\|^2-k)/2$. First, if $\|y-w\|>r'$ with $r'\le r_0$ then $f(y)\le-r'^2/8$. In cases F and U, $\log t\le t-1$ gives $f(y)\le-\|y-w\|^2/2$. In case P (with $k\ge3$), Lemma~\ref{lem:OF43} gives a path from $y$ to the constant matrix $c\mathbf J_k$ of the same Frobenius norm along which $f$ does not decrease; $f(c\mathbf J_k)=k(\log u-(u^2-1)/2)\le-\|c\mathbf J_k-w\|^2/2$ with $u=c\sqrt k$, and $f$ increases from $c\mathbf J_k$ to $w$ along constant matrices. This path from $y$ to $w$ crosses the sphere of radius $r'$ about $w$, and near $w$ the Hessian of $f$ is $L-ww^{\T}-I$, whose eigenvalues are $-2$ and $-(k-2)/(k-1)\le-1/2$; with the bound on third derivatives from (i), $f\le-r'^2/8$ on that sphere since $k^Cr_0\to0$. Second, in all three cases $\Pp(y)/\Pp(w)\le(\|y\|/\sqrt k)^k$ (by Lemma~\ref{lem:OF43} in case P).

A realisation as in (iii) with all $N$ vertices gives $\sum_v\|\eta_v\|^2\le\frac32N^{-\delta}\|\mathsf Z\|^2$, $\mathsf Z\in\R^{2Nd_0}$, whence
\[
 \E\exp\Bigl(\tau\sum_v\|\eta_v\|\Bigr)\le\exp\bigl(CN(\tau d_0^{1/2}N^{-\delta/2}+\tau^2N^{-\delta})\bigr).
\]
\emph{Case $\||x|-w\|>r_0$.} With $\zeta=N^{-\delta/5}$ we have $|\Pp(x+\eta)|\le\Pp(|x|+\zeta\ind)\,\e^{k\|\eta\|/\zeta}$, and the $\eta$ cost $\exp(O(k^2N^{1-3\delta/10}))$ in total. If $\|x\|\le4\sqrt k$, then $|x|+\zeta\ind$ is still at distance $\ge r_0/2$ from $w$, and the shift costs $\exp(O(Nk^C\zeta))$; the gain $\e^{-Nr_0^2/32}$, with $Nr_0^2=N^{1-\delta/16}$, dominates both. If $\|x\|>4\sqrt k$, the second bound on $\Pp$ gives $N\log\frac{\Pp(|x|+\zeta\ind)}{\Pp(w)}-\frac{N(\|x\|^2-k)}2\le-N\|x\|^2/4$.

\emph{Case $\||x|-w\|\le r_0$, wrong signs (P only).} There is a $2\times2$ submatrix of signs with product $-1$. In the expansion of $\per x$, pairing the permutations which use one diagonal of it with those using the other, and noting that all products $\prod|x_{i\pi(i)}|$ are equal up to $1+o(1)$, gives $|\per x|\le(1-k^{-2})\per|x|$. With $u=2k^{3/2}\|\eta\|$, $|\Pp(x+\eta)|\le\Pp(|x|)(1-k^{-2}+\e^{u}-1)\le\Pp(|x|)(1-k^{-2})\e^{2u}$. The gain $\e^{-N/k^2}$ dominates the cost $\exp(Ck^CN^{1-\delta/2})$.

Finally, integrating over the ball of radius $1/N$ about $w$ gives $I_0\ge\Pp(w)^N\e^{-Nk/2}\e^{-Ck^2\log N}$. Hence the contribution of all $x$ which are not good is at most $\e^{-N^{1-\delta/10}}I_0$. The same applies with $R=0$, which localises $I_0$; this and (v) give the proposition, as $|\log\mathsf K|=O(k)$.
\end{proof}

\subsection{Typical states}
Let $\beta=N^{-\delta/100}$ and $M_c=\sum_vn_{vc}$, $n_{vc}=n_c(\sigma_v)$. We say that $\sigma$ is \emph{typical} if for all $c,c',v$
\[
 \Bigl|\frac{M_c}N-\lambda_c\Bigr|\le\beta,\quad\Bigl|\frac1N\sum_vn_{vc}(n_{vc'}-\ind_{c=c'})-b_{cc'}\Bigr|\le\beta,\quad\Bigl|\sum_u(A_H)_{vu}n_{uc}-g\lambda_c\Bigr|\le N\beta.
\]

\begin{lemma}\label{lem:typical}
The total weight $\Wt$ of the atypical $\sigma$ is at most $\e^{-N^{1-\delta/10}}\,CI_*$.
\end{lemma}
\begin{proof}
In cases F and U the counts are constant and all $\sigma$ are typical. In case P, under independent uniform states Hoeffding's inequality and a union bound give a failure probability at most $\e^{-cN\beta^2}$. Let $\mathsf B$ be the set of atypical $\sigma$. On $\||x|-w\|\le r_0$ each monomial of $|x|+|\eta_v|$ is at most its value at $w$ times $\e^{k^{3/2}(r_0+\|\eta_v\|)}$. Together with (vi) above this gives
\[
 \Wt(\mathsf B)\le\PP_{\mathrm{unif}}(\mathsf B)\,\Pp(w)^N\e^{-Nk/2}\e^{CNk^{3/2}r_0}+\e^{-N^{1-\delta/10}}I_0 .
\]
Here $N\beta^2=N^{1-\delta/50}$ dominates $Nk^{3/2}r_0$, and $\Pp(w)^N\e^{-Nk/2}\le I_0\e^{Ck^2\log N}$. So the first term is $\le\e^{-N^{1-\delta/40}}I_0$, and the second is the larger bound. Finally $I_*\ge\mathsf KI_0/2$.
\end{proof}

\subsection{Simplicity}\label{ss:simple}
Fix a typical $\sigma$ with $\Wt(\sigma)>0$. A \emph{place} is a half-edge; cell $c$ has $M_c$ places, $n_{vc}$ of them at $v$, and a vertex carries $k$ places in all. Let $K_c$ join two places of cell $c$ whose vertices are adjacent in $H$. The configurations counted by $\Wt(\sigma)$ are the \emph{families} $(\mathfrak M_c)_c$ of perfect matchings $\mathfrak M_c$ of $K_c$; an edge of some $\mathfrak M_c$ is a \emph{link}. A \emph{double link} is a pair of potential links, on disjoint places, joining the same two vertices. A family with no double link is \emph{simple}.

We have $\deg_{K_c}a=\sum_u(A_H)_{v(a)u}n_{uc}=pM_c(1+O(k\beta))$, and with $\mathsf E$ the incidence matrix of places and vertices, $K_c-p\mathbf J=\mathsf E(A_H-p\mathbf J)\mathsf E^{\T}$, $\|\mathsf E\|^2\le k$, so $\|K_c-p\mathbf J\|\le kgN^{-\delta}$. Also $M_c\ge N/(2k)$. Put $\eps_0=N^{-\delta/200}$, which majorizes $k\beta$, $k^2N^{-\delta}$ and $k^3/N$.

\begin{lemma}\label{lem:paths}
Let $\mathsf M$ be a fixed-point-free involution of the places of cell $c$, $M=M_c$, $r\in\{4,5\}$, and $a,b$ places. The number of $(u_1,\dots,u_{r-1})$ with $a\sim u_1$, $\mathsf Mu_1\sim u_2$, \dots, $\mathsf Mu_{r-1}\sim b$ ($\sim$ in $K_c$) is $M^{r-1}p^r(1+O(\eps_0))$.
\end{lemma}
\begin{proof}
It is $\mathbf e_a^{\T}K\mathsf MK\cdots\mathsf MK\mathbf e_b$, with $r$ factors $K=K_c$. Write $K=p\mathbf J+\Delta$ and replace the $r-2$ inner factors $K$ by $p\mathbf J$ one at a time; each error is at most $\|K\mathbf e_a\|\,\|K\mathbf e_b\|(2M)^{r-3}\|\Delta\|=O(\eps_0M^{r-1})$. Since $\mathsf M$ fixes $\mathbf J$ on both sides, the remaining term is $p^{r-2}M^{r-3}\deg a\,\deg b$.
\end{proof}

\begin{lemma}\label{lem:link}
Let $\mathcal Z$ be a set of double links, $I$ a set of at most two links, and suppose that the set $\mathfrak F$ of families avoiding all members of $\mathcal Z$ and containing $I$ is nonempty; take $\mathfrak F$ with the uniform law. Let $x,y$ be places of cell $c$, not used by $I$, on adjacent vertices, $M=M_c$. Then
\begin{enumerate}
\item[(a)] $\PP(xy\text{ is a link})\le(1+O(\eps_0))/(pM)$;
\item[(b)] if $|I|\le1$ and $xy$ forms no double link of $\mathcal Z$ with the link of $I$, then $\PP(xy\text{ is a link})\ge(1-O(\eps_0))/(pM)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let $\omega\in\mathfrak F$ contain $xy$. Choose $u_1,\dots,u_4$ with partners $u_i'=\mathfrak M_cu_i$ such that $xu_1,u_1'u_2,u_2'u_3,u_3'u_4,u_4'y$ are in $K_c$: by Lemma~\ref{lem:paths} there are $M^4p^5(1+O(\eps_0))$ choices. Discard those for which (E1) the eight places $u_i,u_i'$ are not on eight distinct vertices, different from those of $x,y$; (E2) some $u_i$ lies in a link of $I$; (E3) one of the five new pairs joins two vertices already joined by a link of $\omega$. (E1) costs $O(kM^3)$: a coincidence forces one place attached to some $u_i$ onto a vertex determined by the other choices (the two places of a link are on different vertices). (E2) costs $O(M^3)$. (E3) costs $O(k^2M^3)$: a vertex has at most $k$ links, leading to at most $k$ vertices with at most $k$ places each. So $M^4p^5(1-O(\eps_0))$ choices remain. For each, $\omega'=\omega-\{xy,u_iu_i'\}+\{xu_1,u_1'u_2,u_2'u_3,u_3'u_4,u_4'y\}$ is in $\mathfrak F$ and does not contain $xy$: by (E1) and (E3) the new links are in no double link, and removing links creates none. Conversely, given $\omega'$, $u_1$ and $u_4'$ are the partners of $x,y$; the places $w_1=u_1',w_2=u_2',w_3=u_3'$ determine $u_2,u_3,u_4$ as their successive partners in $\omega'$; and the old links require $u_1\sim w_1$, $\mathfrak M'w_1\sim w_2$, $\mathfrak M'w_2\sim w_3$, $\mathfrak M'w_3\sim u_4'$, where $\mathfrak M'$ is the matching of cell $c$ in $\omega'$. By Lemma~\ref{lem:paths} there are at most $M^3p^4(1+O(\eps_0))$ choices. Double counting gives $\PP(xy)M^4p^5(1-O(\eps_0))\le M^3p^4(1+O(\eps_0))$.

(b) Let $\mathfrak F'$ be the set of $\omega'\in\mathfrak F$ not containing $xy$ in which the partners $x',y'$ of $x,y$ are such that the vertices of $x,y,x',y'$ are distinct and no link outside $I$ joins those of $x$ and $y$. Its probability is $1-O(k^2/\min M)$: by (a), a given partner vertex for $x'$ or $y'$ has probability $O(k/M)$; the event that $x',y'$ share a vertex has probability $O(k/\min M)$ (condition on the link at $x$ and apply (a) with two imposed links); a link between the vertices of $x$ and $y$ is one of at most $k^2$ pairs of places, each of probability $O(1/\min M)$. From $\omega'\in\mathfrak F'$ keep the $(w_1,w_2,w_3)$ as above, $M^3p^4(1+O(\eps_0))$ of them by Lemma~\ref{lem:paths}, such that the eight places $u$ are on distinct vertices, different from those of $x,y$; no $w_i$ or partner lies in $I$; and none of the four restored pairs $u_iu_i'$ joins vertices joined by a link of $\omega'$. These exclusions cost $O(k^2M^2)$. Then $\omega=\omega'-\{xu_1,\dots,u_4'y\}+\{xy,u_iu_i'\}$ is in $\mathfrak F$: the restored links are parallel to none, and $xy$ can be parallel only to the link of $I$, which by hypothesis does not give a member of $\mathcal Z$. Each $\omega$ containing $xy$ arises from at most $M^4p^5(1+O(\eps_0))$ such data. This gives (b).
\end{proof}

\begin{lemma}\label{lem:simple}
$\PP(\text{a uniform family is simple})=\exp(-B_2/(4p)+o(1))$, uniformly for typical $\sigma$.
\end{lemma}
\begin{proof}
Number the potential double links $d_1,d_2,\dots$ and let $d_r=\{\ell_1,\ell_2\}$ with $\ell_1$ in cell $c$, $\ell_2$ in cell $c'$. Then $\PP(\text{none})=\prod_r(1-\pi_r)$, where, with $\mathcal Z=\{d_1,\dots,d_{r-1}\}$, $\pi_r=\PP(\ell_1\mid\mathcal Z\text{ avoided})\,\PP(\ell_2\mid\mathcal Z\text{ avoided},\ell_1)$. By Lemma~\ref{lem:link}, without imposed link and then with $\ell_1$ imposed (note $d_r\notin\mathcal Z$), $\pi_r=(1+O(\eps_0))/(p^2M_cM_{c'})$ uniformly in $r$; positivity of the partial products follows by induction. Since $\pi_r=O(k^2/N^2)$ and $k^C\eps_0\to0$,
\[
 \log\PP(\text{none})=-(1+O(\eps_0))\,\Sigma+o(1),\qquad\Sigma=\sum_r\frac1{p^2M_cM_{c'}}.
\]
Over an edge $vu$ of $H$ and cells $c,c'$ there are $b_{v,cc'}b_{u,cc'}$ ordered pairs $(\ell_1,\ell_2)$, where $b_{v,cc'}=n_{vc}(n_{vc'}-\ind_{c=c'})$; summing over ordered $(v,u)$ and $(c,c')$ counts each double link four times:
\[
 \Sigma=\frac14\sum_{c,c'}\frac{\sum_{v,u}(A_H)_{vu}\,b_{v,cc'}b_{u,cc'}}{p^2M_cM_{c'}}.
\]
Replacing $A_H$ by $p\mathbf J$ changes each of the at most $k^4$ terms by $O(k^6N^{-\delta})$. The main term is $\frac1{4p}\sum_{c,c'}(\sum_vb_{v,cc'})^2/(M_cM_{c'})=B_2/(4p)+O(k^C\beta)$ by typicality. Since $B_2\le k^2$ the claim follows.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:counts}]
The number of simple configurations is $g^{Nk/2}\sum_\sigma\Wt(\sigma)\PP(\text{simple}\mid\sigma)$, which by Lemmas~\ref{lem:typical} and~\ref{lem:simple} equals $g^{Nk/2}I_*\exp(-B_2/(4p)+o(1))$. In case F this number is $C_k$ and $I_0=\pmk^kN^{-nk}$. In case U it is $k!^NN_k$ (the $k$ half-edges at a vertex are labelled) and $I_0=(Nk-1)!!\,N^{-nk}$. In case P it is $S_k$ (cell $(i,l)$ holds the edges of colour $i$ in the first factorization and $l$ in the second) and $I_0=N^{-nk}I_k$. Insert Proposition~\ref{prop:gauss}.
\end{proof}

As a check, for $H=K_N$ ($p=1-1/N$) these give $C_k=\pmk^k\e^{-k(k-1)/4+o(1)}$ and $N_k=\frac{(Nk-1)!!}{k!^N}\e^{-(k^2-1)/4+o(1)}$, the values of \cite[Lemma~3.3]{OF}.

\section{The small blocks in the host}\label{sec:blocks}

Fix $\kappa>0$ with $\kappa<\min(1/200,\delta/(2\cdot10^6))$, let $b=\lceil N^\kappa\rceil$ and $f_b=\Col/P_b$. Then $2b\le 2\lfloor N^{1/200}\rfloor$ and $2b\le 2N^{(\delta/2)/10^6}$ for large $N$.

\begin{proposition}\label{prop:blocks}
Uniformly for $H\in\Hcl_N(c_0/2,\delta/2)$ and $F$ a uniform $b$-factor of $H$,
\begin{equation}\label{eq:B1}
 \E f_b(F)=1+o(1),\qquad\E f_b(F)^2=1+o(1).
\end{equation}
\end{proposition}
\begin{proof}
$K_N$ belongs to the class. By Proposition~\ref{prop:counts}, for $X=C_b,N_b,S_b$ the ratio $X(H)/X(K_N)$ is the \emph{same} quantity
\[
 p^{nb}\exp\Bigl(\frac b{2p}-\frac{b^2}{4p}+\frac{b^2}4+o(1)\Bigr),\qquad p=\deg H/N.
\]
(Subtract the values at $p=1-1/N$.) Hence $\E f_b=C_b(H)/(P_bN_b(H))$ and $\E f_b^2=S_b(H)/(P_b^2N_b(H))$ are $1+o(1)$ times their values on $K_N$. These are $1+o(1)$ by Lemma~\ref{lem:OF41}.
\end{proof}
Consequently $C_b(H)=(1+o(1))P_bN_b(H)$ and $S_b(H)=(1+o(1))P_b^2N_b(H)$.

\begin{proposition}\label{prop:two}
Let $G\in\Hcl_N(c_0,\delta)$ and let $F_1,F_2$ be the unions of the first $b$ and of the next $b$ matchings in a uniform ordered $2b$-tuple of disjoint perfect matchings of $G$. Then $\E f_b(F_1)f_b(F_2)=1+o(1)$.
\end{proposition}
\begin{proof}
The expectation equals $(P_b^2C_{2b}(G))^{-1}\sum_{F_1}\Col(F_1)^2S_b(G\setminus F_1)$, the sum over $b$-factors $F_1$ of $G$. The graph $G\setminus F_1$ is $(g-b)$-regular and belongs to $\Hcl_N(c_0/2,\delta/2)$. Let $N_b'$ be the value of $N_b$ at degree $g-b$; by Proposition~\ref{prop:counts} it depends only on the degree up to $1+o(1)$. So $S_b(G\setminus F_1)=(1+o(1))P_b^2N_b'$, and $\sum_{F_1}\Col(F_1)^2=S_b(G)=(1+o(1))P_b^2N_b$. Also $C_{2b}(G)=\sum_{F_1}\Col(F_1)C_b(G\setminus F_1)=(1+o(1))P_b^2N_bN_b'$.
\end{proof}

\section{Existence of factors and alternating switchings}\label{sec:switching}

Throughout Sections~\ref{sec:switching} and~\ref{sec:motifs}, $G\in\Hcl_N(c_0,\delta)$ is the host, $A_*$ its adjacency matrix, $g$ its degree and $R=A_*/g-\Pi$.

\subsection{Existence}
\begin{lemma}\label{lem:tutte}
$G$ has a perfect matching.
\end{lemma}
\begin{proof}
Put $\eps_N=N^{-\delta}$. By the norm bound, $|e(X,Y)-g|X||Y|/N|\le g\eps_N(|X||Y|)^{1/2}$ (ordered pairs), so $e(X,Y)>0$ if $|X|,|Y|>\eps_NN$. Let $S\subset[N]$; we count the components of $G-S$. If $|S|\ge N/2$ there are at most $N-|S|\le|S|$ of them. Let $|S|<N/2$. If all components had at most $N/8$ vertices, some union $X$ of components would have size in $[N/8,N/4]$, the rest having size $\ge N/4$, with no edge between them: impossible. So the largest component has more than $N/8$ vertices and the others together at most $\eps_NN$. If $C$ is such a small component, each of its vertices has at least $g-|C|+1$ neighbours in $S$; hence $|S|\ge g-\eps_NN$, and $C$ sends at least $|C|(g-|C|+1)\ge g$ edges to $S$. As $S$ receives at most $g|S|$ edges, there are at most $|S|$ small components, so at most $|S|+1$ components. The number of odd ones is $\equiv N-|S|\equiv|S|\pmod 2$, hence at most $|S|$. (For $S=\varnothing$ there is no small component, as it would need $0\ge g-\eps_NN$.) Apply Tutte's theorem \cite{Tutte}.
\end{proof}

\begin{lemma}\label{lem:capacity}
Let $H$ be a $\Delta$-regular bipartite graph on $m+m$ vertices and $0\le a\le\Delta$. The number of its $a$-factors is at least $\binom\Delta a^m(\Delta+1)^{-m}$.
\end{lemma}
\begin{proof}
This is an application of the capacity method of Gurvits \cite{Gurvits}; we give the argument.
Let $P(y)=\prod_xe_a(y_{N(x)})$, the product over the left vertices of elementary symmetric polynomials. The coefficient of $\prod_iy_i^a$ is the number sought. By the arithmetic--geometric mean inequality applied to the $\binom\Delta a$ monomials of each factor, $\inf_{y>0}P(y)/\prod y_i^a=\binom\Delta a^m$. The polynomial $P$ is real stable. As a polynomial in $y_1$, the other variables being positive, it has nonnegative coefficients $p_h$, degree $\le\Delta$, and real roots, so $(p_h)$ is log-concave without internal zeros. Hence there is $t>0$ with $p_at^a=\max_hp_ht^h$ (or $p_a=0$ and $\inf_tP/t^a=0$), and $p_a\ge(\Delta+1)^{-1}\inf_{t>0}P(t,y')/t^a$. The coefficient $p_a(y')$ is again real stable with nonnegative coefficients and degree $\le\Delta$ in each variable \cite{Wagner}. Iterate over the $m$ variables.
\end{proof}

\begin{lemma}\label{lem:factors}
For every $0\le j\le g$ with $Nj$ even, $G$ has a $j$-factor; and if each edge of $G$ is kept independently with probability $p=j/g$, the probability that all degrees equal $j$ is at least $\exp(-CN\log N)$.
\end{lemma}
\begin{proof}
The cases $j=0,g$ are trivial. Let first $g=2\Delta$, $j=2a$. Orient $G$ along Eulerian circuits; this gives a $\Delta$-regular bipartite graph (out-copies, in-copies), whose $a$-factors give, injectively, $j$-factors of $G$. Each has probability $p^{Na}(1-p)^{N(\Delta-a)}$, so by Lemma~\ref{lem:capacity} the probability is at least $[\binom\Delta ap^a(1-p)^{\Delta-a}]^N(\Delta+1)^{-N}\ge(\Delta+1)^{-2N}$, $a$ being the mode of the binomial law.

Other parities. If $g$ is odd, remove a perfect matching $M_1$ (Lemma~\ref{lem:tutte}), and impose it in the factor if $j$ is odd. If $g$ is even and $j$ odd, remove $M_1$ and then $M_2$, impose $M_1$ and exclude $M_2$. (Removing a matching changes the adjacency matrix by norm $1$, so Lemma~\ref{lem:tutte} still applies.) There remain a graph $G'$ of even degree $g'$ and an even demand $j'$ with $|g-g'|\le2$, $|j-j'|\le1$. Fixing the states of the edges of $M_1\cup M_2$ costs at most $g^{O(N)}$. On $G'$ the computation above holds with $p'=j'/g'$. On the event that all degrees of $G'$ equal $j'$ the number of edges is $p'|E(G')|$, so passing from $p'$ to $p$ multiplies its probability by exactly $\exp(-|E(G')|\,\mathrm{kl}(p'\|p))$, the binary relative entropy; and $\mathrm{kl}(p'\|p)\le(p'-p)^2/(p(1-p))=O(1/g)$. This factor is $\e^{-O(N)}$.
\end{proof}

\subsection{Switching along alternating paths}
Let $G=A\sqcup B$ with $A$ $k$-regular, $1\le k\le g/2$, and $B$ $l$-regular, $l=g-k$. Let $P=A/k$, $Q=B/l$ (symmetric doubly stochastic matrices), $\pi=k/g$, $\piq=1-\pi\ge\frac12$. Let $E$ be a set of boundedly many edges of $A$, and $x\ne y$ with $xy\in G\setminus E$.

Let $T=2t+1$. A \emph{removal sequence} is $x=z_0,z_1,\dots,z_T=y$ with steps alternately in $B,A,\dots,B$ (word $QPQ\cdots Q$); an \emph{addition sequence} has steps in $A,B,\dots,A$. It is \emph{valid} if the $z_i$ are distinct and no step is an edge of $E$. The \emph{weight} of a sequence is the product of the entries of $P,Q$ along its steps; $U_-$ and $U_+$ are $N$ times the total weight of the valid removal and addition sequences. If $xy\in A$, exchanging the two colours on the cycle formed by a valid removal sequence and $xy$ gives a $k$-regular $A'\supset E$ with $xy\notin A'$, in which the same sequence is a valid addition sequence; this is a bijection between these two kinds of pairs.

Two facts: (i) a product of doubly stochastic matrices containing a factor $Q$ has all entries $\le1/l$; (ii) for a repetition $z_i=z_{i+s}$ the total weight of the sequences is $\sum_z\mathrm{Pre}_{xz}(M_s)_{zz}\mathrm{Suf}_{zy}$, where $M_s$ is the product of the $s$ repeated steps and $\mathrm{Pre},\mathrm{Suf}$ those before and after. It vanishes if $s=1$ (no loops), $s=2$ ($A,B$ disjoint) or $s=T$ ($x\ne y$).

\begin{lemma}\label{lem:presence}
Let $\PP$ be a law on the $k$-factors $A$ of $G$ whose ratio of probabilities before and after any switching of length $T+1$ ($T$ fixed, large in terms of $c_0$) is bounded. Then $\PP(F\subset A)\le(Ck/N)^{|F|}$ for every bounded set $F$ of edges of $G$.
\end{lemma}
\begin{proof}
This is clear if $k\ge c_0N/10$. Otherwise $Q-\Pi=(gR+k\Pi-A)/l$ with $\|k\Pi-A\|\le k\le g/10$, so $\|Q-\Pi\|\le1/4$. Now $QP\cdots Q-\Pi$ is the product of the centred matrices, $\|(Q-\Pi)\mathbf e_x\|\le l^{-1/2}$ at both ends, and there are $t-1$ inner factors $Q$. So $N|(QP\cdots Q)_{xy}-1/N|\le Nl^{-1}4^{-(t-1)}\le\frac18$ for $t$ large. Remove the invalid sequences. A repetition with $3\le s<T$: $M_s$ contains a $Q$, and there remains a nonempty prefix or suffix, which contains $Q$ since the word begins and ends with $Q$; by (i), (ii), $N$ times the weight is $O(1/N)$. An edge $uv\in E$ used at some step: that step is a $P$, between two $Q$'s, so $N$ times the weight is $N\,\mathrm{Pre}_{xu}k^{-1}\mathrm{Suf}_{vy}=O(1/(Nk))$. Hence, taking $E=F\setminus\{e\}$, $e=xy\in F$: $U_-\ge\frac12$ when $F\subset A$. Also $U_+\le N/l\le C$. There are $U_-l^{t+1}k^t/N$ removal sequences and $U_+k^{t+1}l^t/N$ addition sequences, so double counting gives
\[
 \PP(F\subset A)\frac{l^{t+1}k^t}{2N}\le C\,\PP(E\subset A,\,e\notin A)\,\frac{k^{t+1}l^t}{N}.
\]
Hence $\PP(F\subset A)\le C'(k/N)\,\PP(E\subset A)$; iterate.
\end{proof}

Let $d_E=\deg_E(x)+\deg_E(y)$.

\begin{lemma}\label{lem:small}
Let $\alpha<\delta/10$, $k<N^{1-\alpha}$ and $t\ge6/\alpha$. Then $U_-=1+O(1/N)$, and if $xy\in B$
\[
 U_+=1-\frac{d_E}k+O\Bigl(\frac1N+\frac{\deg_E(x)\deg_E(y)}{k^2}+\frac{(A^2)_{xy}}{k^2}\Bigr).
\]
\end{lemma}
\begin{proof}
Here $\|Q-\Pi\|\le CN^{-\alpha}$, so every alternating product with at least $t$ factors $Q$ has entries $1/N+O(N^{-5})$. For $U_-$ the unrestricted total is $1+O(N^{-4})$ and the invalid sequences weigh $O(1/N)$, as in the previous proof.

For $U_+$ (word $PQ\cdots P$) the unrestricted total is $1+O(N^{-4})$. Repetitions $3\le s\le T-1$: $M_s$ contains a $Q$, so $N$ times the weight is at most $C(\mathrm{Pre}\,\mathrm{Suf})_{xy}$, which is $O(1/N)$ if $\mathrm{Pre}$ or $\mathrm{Suf}$ contains a $Q$. Otherwise both have length at most $1$. If $T-s=1$ then $\mathrm{Pre\,Suf}=P$ and $P_{xy}=0$ as $xy\in B$. If $T-s=2$ with one step on each side, $(P^2)_{xy}=(A^2)_{xy}/k^2$; the other splittings leave $PQ$ or $QP$ on one side. An edge of $E$ at an inner step weighs $O(1/(Nk))$. An edge of $E$ at the first step: $z_1=v$ with $xv\in E$; $N$ times the weight is $k^{-1}N(Q\cdots P)_{vy}=k^{-1}(1+O(N^{-4}))$, in total $\deg_E(x)/k\cdot(1+O(N^{-4}))$; similarly at the last step. Both at once weigh $O(\deg_E(x)\deg_E(y)/k^2)$. The Bonferroni inequalities for these three families of events (first step, last step, the rest) give the formula.
\end{proof}

\begin{lemma}\label{lem:codeg}
Under the assumption of Lemma~\ref{lem:presence},
\[
 \E\Bigl[\ind_{\{E\subset A\}}\frac{(A^2)_{xy}}{k^2}\Bigr]\le C\pi^{|E|}\Bigl(\frac1N+\frac{\ind_{\{|E|\ge2\}}}{k^2}\Bigr).
\]
\end{lemma}
\begin{proof}
$(A^2)_{xy}=\sum_w\ind_{\{xw,wy\in A\}}$. For $w$ off the vertices of $E\cup\{x,y\}$ Lemma~\ref{lem:presence} gives $C\pi^{|E|}(k/N)^2$, and the sum over $w$ divided by $k^2$ is $O(\pi^{|E|}/N)$. For the boundedly many other $w$: if $xw,wy\in E$ (then $|E|\ge2$) the term is at most $C\pi^{|E|}/k^2$; if one of them is in $E$, $C\pi^{|E|}(k/N)/k^2$; if none, $C\pi^{|E|}(k/N)^2/k^2$.
\end{proof}

\begin{lemma}\label{lem:large}
Fix an odd $T>100/\delta$, let $\alpha\le\delta/(10^4T)$, $k\ge N^{1-\alpha}$, and suppose $\|P-\Pi\|,\|Q-\Pi\|\le\eps_1:=N^{-\delta/2}$. Let $C_T=\sum_{s=3}^{T-2}(T+1-s)$. Then, for $xy\in A$ in the first formula and $xy\in B$ in the second,
\[
 U_-=1-\frac{C_T}N+\mathcal E_-,\qquad U_+=1-\frac{C_T}N-\frac{d_E}k+\mathcal E_+,
\]
where $|\mathcal E_\pm|\le\mathsf e(x,y)$ for a function $\mathsf e$, depending on $A$ but not on $E$ (for $|E|$ bounded), whose average over the pairs $x\ne y$ is $O(N^{-1-\delta/3})$ for every $A$ satisfying the assumption.
\end{lemma}
\begin{proof}
The unrestricted total is $1+O(N\eps_1^T)=1+O(N^{-40})$. \emph{One repetition}, $3\le s\le T-2$: $(M_s-\Pi)_{zz}=\mathbf e_z^{\T}\prod(X_i-\Pi)\mathbf e_z$, $X_i\in\{P,Q\}$, with at least one factor between the first and the last; since $\|X\mathbf e_z\|\le k^{-1/2}$, $|(M_s)_{zz}-1/N|\le\eps_1/k$. So $N$ times the weight is $K_{xy}(1+O(N\eps_1/k))$, where $K=\mathrm{Pre\cdot Suf}$ is a product of at least two of $P,Q$, not depending on $E$. The average of $K_{xy}$ over $x\ne y$ is at most $1/(N-1)$; and $K-\Pi=\prod(X_i-\Pi)$ has Frobenius norm at most $(N/k)^{1/2}\eps_1$, so the average of $|K_{xy}-1/N|$ is $O(N^{-1+\alpha/2-\delta/2})$. Hence each repetition weighs $1/N$ up to an error of average $O(N^{-1-\delta/3})$; there are $T+1-s$ positions at distance $s$. \emph{$s=T-1$}: $z_0=z_{T-1}$ forces the last step to be the edge $xy$, which has the wrong colour; likewise $z_1=z_T$. \emph{An edge of $E$ at an inner step}: two positions are fixed, $T-3$ vertices are free and each step weighs at most $1/k$, so $N$ times the weight is $O(N^{-2+\alpha T})$. \emph{An edge of $E$ at the first or last step} (addition only, since removal sequences begin and end in $B$): the exact computation of Lemma~\ref{lem:small} gives $\frac{d_E}k(1+O(N^{-40}))$. \emph{Two of these events at once}: two independent equations between the $z_i$, or an impossibility; at most $T-3$ vertices remain free: $O(N^{-2+\alpha T})$. The two Bonferroni inequalities conclude.
\end{proof}

\section{Subgraph counts in a random factor}\label{sec:motifs}

Let $\Cf$ be a fixed finite family of connected simple graphs each containing a cycle, and $\nu_j$ the uniform law on the $j$-factors $F_j$ of the host $G$. For $F\in\Cf$ let $I_F=\inj(F,G)$,
\[
 T_F(H)=\frac{\inj(F,H)}{j^{e(F)}},\qquad t^*_F(j)=\frac{I_F}{g^{e(F)}}\Bigl(1-\iota(F)\Bigl(\frac1j-\frac1g\Bigr)\Bigr),\qquad\Delta(H)=\sum_{F\in\Cf}|T_F(H)-t^*_F(j)|
\]
for a $j$-factor $H$ of $G$.

\begin{proposition}\label{prop:motifs}
There is $\omega>0$ such that for every $K$ there are $j_0=j_0(K)$ and $C_K$ with $\E_{\nu_j}\exp\bigl(Kj^{1+\omega}\Delta\bigr)\le C_K$ for all $j_0\le j\le g$ with $Nj$ even.
\end{proposition}

The proof occupies the section.

\subsection{Reduction and parameters}
For $j=g$, $\Delta=0$. Otherwise let $k=\min(j,g-j)\ge1$ and let $A$ be whichever of $H$, $G\setminus H$ has degree $k$; then $\nu_j$ corresponds to the uniform law on the $k$-factors $A$. For signs $c_F\in\{\pm1\}$ put $V=\sum_Fc_FT_F(H)$ and let $\PP_s\propto\e^{sV}$, $0\le s\le j^{1+\omega}$.

Let $m_0$ bound $e(F)$ on $\Cf$; let $T>100/\delta$ be odd, and large enough in terms of $c_0$ for Lemma~\ref{lem:presence}; $\alpha=\delta/(10^4(T+m_0+1))$; $\omega=\alpha/50$; $T'$ odd with $(T'-1)/2\ge6/\alpha$, also large enough for Lemma~\ref{lem:presence}. There are three regimes: (a) $k=j<N^{1-\alpha}$ ($H=A$); (b) $k=g-j<N^{1-\alpha}$ ($H=G\setminus A$); (c) $k\ge N^{1-\alpha}$. We use length $T'$ in (a), (b) and $T$ in (c).

\emph{Variation of $V$ under a switching} $H\to H'$ along a cycle $\mathcal O$ of bounded length. The graph $H\cup H'$ has degrees at most $j+C$. A modified injection uses an edge of $\mathcal O$; extending it along a spanning tree of $F$ through that edge shows $|\inj(F,H')-\inj(F,H)|\le Cj^{v-2}$, so $|\Delta T_F|\le Cj^{v-2-e}\le Cj^{-2}$, and $\le Cj^{-3}$ if $e(F)\ge v(F)+1$. So $s|\Delta V|\le Cj^{-1+\omega}=o(1)$: the ratios of weights are bounded, and Lemmas~\ref{lem:presence} and~\ref{lem:codeg} apply to $\PP_s$.

In what follows $F$ is a labelled graph with $f\le m_0$ vertices and $h\le m_0$ edges (a member of $\Cf$ or a spanning subgraph of one). A \emph{placement} $\varphi$ is an injection of $V(F)$ into $[N]$; it is \emph{admissible} if $\varphi F\subset G$. Let $\av X=(N)_f^{-1}\sum_{\varphi\text{ admissible}}X(\varphi)$, an average over \emph{all} injections in which the others count $0$. We write $F,E$ for $\varphi F,\varphi E$.

\subsection{The switching identity}
Let $\varphi$ be admissible, $e\in F$, $E=F\setminus\{e\}$, $xy=\varphi e$, and let $\mathsf w=l^{-(t+1)}k^{-t}$ be the weight of a removal sequence (that of an addition sequence is $\mathsf wl/k$; here $T$ stands for the length in use and $T=2t+1$). Then
\begin{equation}\label{eq:switchid}
 \Bigl|\E_s[\ind_{\{F\subset A\}}U_-]-\frac{\pi}{\piq}\,\E_s[\ind_{\{E\subset A,\,e\notin A\}}U_+]\Bigr|\le\Def_\varphi:=2s\,\E_s\Bigl[\ind_{\{F\subset A\}}\sum_{\gamma\text{ valid removal}}N\mathsf w\,|\Delta V(\gamma)|\Bigr],
\end{equation}
because both terms on the left are sums of $N\mathsf w$ over the same pairs, weighted by the probability before and after the switching, and $|1-\e^{s\Delta V}|\le2s|\Delta V|$.

\subsection{The defect}
\begin{lemma}\label{lem:defa}
In regime (a), $\av\,\pi^{-h}\Def\le C(j^{-2+\omega}+j^{\omega}/N)$.
\end{lemma}
\begin{proof}
Members $M\in\Cf$ with $e(M)\ge v(M)+1$ contribute $s\cdot Cj^{-3}$, by $U_-\le C$ and Lemma~\ref{lem:presence}: this is $j^{-2+\omega}$. Let $M\in\Cf$ be unicyclic, $v=v(M)=e(M)$. Injections using two edges of $\mathcal O$ fix at least three vertices; there are at most $Cj^{v-3}$ (spanning tree through both), again giving $j^{-2+\omega}$. The others use one edge $a\in\mathcal O$ and have their other edges in $H=A$. So it suffices to bound, for each position $a$ on the cycle and each oriented edge $\mathsf f\in M$,
\[
 X=\frac1{(N)_f}\sum_\varphi\sum_zN\mathsf w\sum_{\psi:\,\psi\mathsf f=a}\PP_s\bigl(\varphi F\cup P_A(z)\cup\psi(M-\mathsf f)\subset A\bigr),
\]
where $z=(z_1,\dots,z_{T'-1})$ are the inner vertices of a simple path, $P_A(z)$ is the set of its $t$ edges in $A$, and $\psi$ runs over injections of $M$ sending $\mathsf f$ onto $a$. By Lemma~\ref{lem:presence} the probability is at most $(Ck/N)^{|\mathsf U|}$, $\mathsf U$ the union, and $N\mathsf w\le C(Nk)^{-t}$. Split into boundedly many cases according to which names coincide.
\emph{The placement}: $(N)_f$ choices, compensating the normalisation, and $h$ edges whose factor $(k/N)^h$ is absorbed by $\pi^{-h}$.
\emph{The path}: its edges in $A$ are $z_1z_2,z_3z_4,\dots$, disjoint and covering all inner vertices. Such a pair with two new vertices contributes $N^2\cdot k/N=Nk$; with one new vertex, $N\cdot k/N=k$; with none, at most $1$. Divided by $Nk$, each factor is $\le1$.
\emph{The motif}: let $W_0$ be the set of vertices of $M$ sent by $\psi$ to vertices already named, $r=|W_0|\ge2$ (it contains the ends of $\mathsf f$). The edges of $M$ with an end outside $W_0$ are new and distinct; let $\mu$ be their number. The factor is at most $N^{v-r}(k/N)^\mu$. Since $M$ is unicyclic, at most $r$ edges lie inside $W_0$, so $\mu\ge v-r$ and the factor is at most $k^{v-r}\le k^{v-3}$ if $r\ge3$. If $r=2$, only $\mathsf f$ joins the two vertices ($M$ is simple), so $\mu=v-1$ and the factor is $k^{v-1}/N$.
Hence $\pi^{-h}X\le C(k^{v-1}/N+k^{v-3})$. Multiplying by $sj^{-v}$, with $j=k$, gives the claim.
\end{proof}

\begin{lemma}\label{lem:defb}
In regime (b), $\av\,\pi^{-h}\Def\le CN^{-1+\omega}$.
\end{lemma}
\begin{proof}
Here $j\ge g/2$, $|\Delta V|\le Cj^{-2}$, $U_-\le C$; use Lemma~\ref{lem:presence}.
\end{proof}

\emph{A good event, regime (c).} Keep each edge of $G$ in $A$ independently with probability $\pi$ and let $Y=A-\pi A_*$. For a unit vector $x$ Hoeffding's inequality gives $\PP(|x^{\T}Yx|>\tau)\le2\e^{-\tau^2}$; with a $\frac14$-net of $9^N$ points and $\tau=N^{0.65}/2$, $\PP(\|Y\|>N^{0.65})\le\e^{-cN^{1.3}}$. Conditioning on being a $k$-factor costs $\e^{O(N\log N)}$ (Lemma~\ref{lem:factors}) and the tilt $\e^{2s\max|V|}=\e^{O(N^{1+\omega})}$ (as $|V|\le CN/j$). So $\PP_s(\|Y\|>N^{0.65})\le\e^{-cN^{1.3}/2}$. Off that event, $P-\Pi=Y/k+R$ has norm at most $2N^{-\delta}$ and $Q-\Pi=(g/l)R-(k/l)(P-\Pi)$ at most $4N^{-\delta}$. So the assumption of Lemma~\ref{lem:large} holds, and $\|A_H-(j/N)\mathbf J\|\le4jN^{-\delta}$ ($H=A$ or $G\setminus A$).

\begin{lemma}\label{lem:rooted}
Let $M$ be a simple graph with $v$ vertices, $\mathsf f=ab\in M$, $A_H$ the adjacency matrix of a graph, $p=j/N$, and $\mathsf H(u,u')=\sum\prod_{cd\in M-\mathsf f}(A_H)_{z_cz_d}$, the sum over $z\in[N]^{V(M)}$ with $z_a=u$, $z_b=u'$. Then
\[
 \sum_{u,u'}\bigl|\mathsf H(u,u')-N^{v-2}p^{e(M)-1}\bigr|\le(e(M)-1)\,N^{v-1}\,\|A_H-p\mathbf J\|.
\]
\end{lemma}
\begin{proof}
With $\sigma(u,u')$ the sign of the difference, the sum is $\sum_z\sigma(z_a,z_b)\bigl[\prod_{M-\mathsf f}(A_H)-p^{e(M)-1}\bigr]$. Replace the edges one at a time. In the term where $cd$ carries $A_H-p\mathbf J$, fix all $z$ except $z_c,z_d$: it has the form $\sum\alpha(z_c)(A_H-p\mathbf J)_{z_cz_d}\beta(z_d)$ with $|\alpha|,|\beta|\le1$, because no other edge of $M-\mathsf f$ joins $c,d$ and $\{a,b\}\ne\{c,d\}$, so that $\sigma$ depends on at most one of $z_c,z_d$. It is at most $N\|A_H-p\mathbf J\|$ in absolute value.
\end{proof}

\begin{lemma}\label{lem:defc}
In regime (c), $\av\,\pi^{-h}\Def\le CN^{-1-\delta/2}$.
\end{lemma}
\begin{proof}
Off the good event, $\Def_\varphi$ receives at most $2sC\,\PP_s(\text{bad})$, which is negligible. Work on the good event. For unicyclic $M$ and oriented $\mathsf f$ let $R_{\mathsf f}(u,u')$ be the number of injections with $\mathsf f\mapsto(u,u')$ and $M-\mathsf f\subset H$; $|R_{\mathsf f}-\mathsf H_{\mathsf f}|\le CN^{v-3}$ for $u\ne u'$. Let $D(u,u')=\sum_{\mathsf f}|R_{\mathsf f}(u,u')-N^{v-2}p^{v-1}|$. By Lemma~\ref{lem:rooted} the average of $D$ over $u\ne u'$ is at most $C(N^{v-3}jN^{-\delta}+N^{v-3})$. The edges of $\mathcal O$ are alternately added to $H$ and removed ($\epsilon_a=\pm1$, $\sum\epsilon_a=0$) and
\[
 \inj(M,H')-\inj(M,H)=\sum_{a\in\mathcal O}\epsilon_a\sum_{\mathsf f}R_{\mathsf f}(a)+O(j^{v-3}).
\]
The constant $N^{v-2}p^{v-1}$ cancels, so $|\Delta T_M|\le j^{-v}\sum_{a\in\mathcal O}D(a)+Cj^{-3}$. Drop the indicators of $F$ and of validity. For a step $m$ of the path, summing over $x,y$ and all sequences, and using that the rows and columns of $P,Q$ have sum $1$,
\[
 \sum_{x,y}\sum_z\mathsf w\,D(z_{m-1},z_m)=\sum_{u,u'}(X_m)_{uu'}D(u,u')\le\frac1k\sum_{u,u'}D(u,u'),\qquad X_m\in\{P,Q\}.
\]
For the closing edge $a=xy$, $\sum_zN\mathsf w\le N(QP\cdots Q)_{xy}\le C$. Hence $\av_\varphi\sum_\gamma N\mathsf w\sum_{a\in\mathcal O}D(a)\le C(N/k)\cdot(\text{average of }D)$. Since $j\ge k\ge N^{1-\alpha}$,
\[
 \av\sum_\gamma N\mathsf w\,|\Delta V|\le CN^{\alpha}j^{-v}N^{v-3}(jN^{-\delta}+1)+Cj^{-3}\le CN^{-2-\delta+\alpha m_0}+CN^{-3+3\alpha},
\]
the motifs with $e(M)\ge v+1$ being part of the term $Cj^{-3}$. Multiply by $2s\le2N^{1+\omega}$ and $\pi^{-h}\le CN^{\alpha m_0}$.
\end{proof}

\subsection{Inclusion probabilities and conclusion}
Let $p_F(\varphi)=\pi^{-h}\PP_s(\varphi F\subset A)$. It vanishes if $\varphi$ is not admissible and is bounded otherwise; $p_\varnothing=1$.

\begin{lemma}\label{lem:inclusion}
For admissible $\varphi$, $p_F(\varphi)=1-\iota(F)\bigl(\frac1k-\frac1g\bigr)+r_F(\varphi)$, where $\av|r_F|$ is at most {\rm(a)} $C(j^{-2+\omega}+j^\omega/N)$; {\rm(b)} $C(N^{-1+\omega}+\ind_{\{h\ge3\}}k^{-2})$; {\rm(c)} $CN^{-1-\delta/4}$.
\end{lemma}
\begin{proof}
Induction on $h$; for $h=0$, $r=0$. Let $e\in F$, $E=F\setminus\{e\}$, and write $U_-=D_0+\mathcal E_-$, $U_+=D_0-d_E/k+\mathcal E_+$, with $D_0=1$ in (a), (b) (Lemma~\ref{lem:small}) and $D_0=1-C_T/N$ in (c) (Lemma~\ref{lem:large}). Insert this in \eqref{eq:switchid}, use $\PP(E\subset A,e\notin A)=\PP(E\subset A)-\PP(F\subset A)$, and divide by $\pi^h$:
\[
 D_0\,p_F=\frac{p_E-\pi p_F}{\piq}\Bigl(D_0-\frac{d_E}k\Bigr)+\mathrm{err},
\]
\[
 |\mathrm{err}|\le\frac{\pi^{-(h-1)}}{\piq}\E_s\bigl[\ind_{\{E\subset A,e\notin A\}}|\mathcal E_+|\bigr]+\pi^{-h}\E_s\bigl[\ind_{\{F\subset A\}}|\mathcal E_-|\bigr]+\pi^{-h}\Def .
\]
\emph{Average of the error.} In (a), (b) the term with $\mathcal E_-$ is $O(1/N)$, and the term with $\mathcal E_+$ is $O(1/N+\ind_{\{h\ge3\}}k^{-2})$ by Lemmas~\ref{lem:presence} and~\ref{lem:codeg} (with $|E|=h-1$; the product $\deg_E(x)\deg_E(y)$ is nonzero only if $|E|\ge2$). Add Lemma~\ref{lem:defa} or~\ref{lem:defb}. In (c), on the good event $\ind_{\{E\subset A\}}|\mathcal E_\pm|\le\mathsf e(x,y)$, of average $O(N^{-1-\delta/3})$; off it $\mathcal E_\pm$ is bounded and the probability negligible. With $\pi^{-h}\le CN^{\alpha m_0}$ and Lemma~\ref{lem:defc} the average is $O(N^{-1-\delta/4})$.

\emph{Solving.} Since $\pi/k=1/g$,
\[
 p_F=p_E\,\frac{D_0-d_E/k}{D_0-d_E/g}+\frac{\piq\,\mathrm{err}}{D_0-d_E/g}.
\]
The coefficient is bounded; it equals $1$ if $d_E=0$, and $1-d_E(\frac1k-\frac1g)+O(1/(Nk))$ otherwise. An admissible $\varphi$ for $F$ is admissible for $E$, and $\iota(F)=\iota(E)+d_E$. A product of two corrections occurs only if $h\ge3$ and is $O(k^{-2})$; and $O(1/(Nk))$ is within each of the three bounds (in (c) it is $O(N^{-2+\alpha})$). This closes the induction.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:motifs}]
In regimes (a), (c) with $H=A$, Lemma~\ref{lem:inclusion} estimates $(j/g)^{-h}\PP_s(\varphi F\subset H)$. If $H=G\setminus A$ ($k=g-j$), then $\PP_s(\varphi F\subset H)=\sum_{J\subset F}(-\pi)^{|J|}p_J$ over the spanning subgraphs $J$. The main terms give $\sum_J(-\pi)^{|J|}(1-\iota(J)(\frac1k-\frac1g))=\piq^{h}-(\frac1k-\frac1g)\,\iota(F)\,\pi^2\piq^{h-2}$. As $\piq=j/g$ and $(\pi/\piq)^2(\frac1k-\frac1g)=\frac1j-\frac1g$, we get
\[
 (j/g)^{-h}\PP_s(\varphi F\subset H)=1-\iota(F)\Bigl(\frac1j-\frac1g\Bigr)+O\Bigl(\sum_{J\ne\varnothing}\pi^{|J|}|r_J|\Bigr).
\]
In (b), $\pi\le CN^{-\alpha}$, so $\pi|r_J|$ has average $O(N^{-1-\alpha+\omega})$ (the term $k^{-2}$ occurs only for $|J|\ge3$, and $\pi^3k^{-2}=O(N^{-2})$). In all regimes therefore
\[
 \av\Bigl|(j/g)^{-h}\PP_s(\varphi F\subset H)-1+\iota(F)\Bigl(\frac1j-\frac1g\Bigr)\Bigr|\le Cj^{-1-2\omega}:
\]
in (a), $N\ge j^{1+\alpha}$; in (b), $j\le N$; in (c), $2\omega\le\delta/4$. Now for $F\in\Cf$, $\E_sT_F=j^{-h}\sum_\varphi\PP_s(\varphi F\subset H)=\frac{(N)_v}{g^h}\av\bigl[(j/g)^{-h}\PP_s(\varphi F\subset H)\bigr]$, $(N)_v\av1=I_F$, and $(N)_v/g^h=O(1)$ since $v\le h$. So $|\E_sT_F-t^*_F(j)|\le Cj^{-1-2\omega}$, uniformly in $s$ and in the signs. Since $\frac{\dif}{\dif s}\log\E_{\nu_j}\e^{s\sum c_F(T_F-t^*_F)}=\E_s\sum c_F(T_F-t^*_F)$, integrating and summing over the signs gives $\E_{\nu_j}\e^{s\Delta}=O(1)$ for $s\le j^{1+\omega}$. Replace $\omega$ by $\omega/2$; then $Kj^{1+\omega/2}\le j^{1+\omega}$ for $j\ge j_0(K)=K^{2/\omega}$.
\end{proof}

\section{Norms, concentration on the complete graph, and reference values}\label{sec:reference}

\subsection{Choice of constants}\label{ss:constants}
In order: $\delta$; $\kappa$ as in Section~\ref{sec:blocks}; $\ell=\lceil2/\kappa\rceil+2$; $\rho=\delta/(4\ell)$; $L\ge2\ell$ satisfying the condition of Lemma~\ref{lem:zero} for this $\rho$ (then also for $\rho=1/3$); the family $\Cf$ of connected simple graphs with a cycle and at most $L$ edges; and $\omega$ given by Proposition~\ref{prop:motifs} for $\Cf$. From now on $\Sf_j$ is the set of $j$-factors of the host $G$, $\nu_j$ the uniform law on it, and $\Delta$ is as in Section~\ref{sec:motifs}. By Proposition~\ref{prop:motifs}, for $j\ge b$,
\begin{equation}\label{eq:D}
 \E_{\nu_j}\Delta\le Cj^{-1-\omega},\qquad\nu_j(\Delta>1/j)\le C\e^{-j^{\omega}}.
\end{equation}

\subsection{Norms}
\begin{lemma}\label{lem:norm}
For $j\ge b$ and $H\in\Sf_j$ with $\Delta(H)\le1/j$: $\|A_H/j-\Pi\|\le j^{-\rho}$.
\end{lemma}
\begin{proof}
$\|A_H/j-\Pi\|^{2\ell}\le\tr(A_H/j)^{2\ell}-1=\sum_\sigma\inj(Q_\sigma,H)\,j^{-2\ell}-1$, the sum over the quotients $Q_\sigma$ of the cycle $C_{2\ell}$ given by closed walks. Trees have at most $\ell$ edges and give at most $Nj^{-\ell}\le1/j$. A quotient with a cycle, other than $C_{2\ell}$, gives $T_Qj^{e(Q)-2\ell}$; if $e(Q)<2\ell$ this is $O(1/j)$ since $t^*_Q$ is bounded; if $e(Q)=2\ell$ then $v(Q)<e(Q)$, $t^*_Q=O(1/N)$ and again $T_Q=O(1/j)$. Finally $I_C=N^{v}(g/N)^{e}(1+O(N^{-\delta}))$ (replace the edges of $A_*$ by $\frac gN\mathbf J$ one at a time), so $|T_{C_{2\ell}}-1|\le\Delta+|t^*_{C_{2\ell}}-1|=O(1/j+N^{-\delta})$. The total is $O(j^{-\delta})=O(j^{-4\rho\ell})$.
\end{proof}

\begin{lemma}\label{lem:colours}
Let $H_j$ be the union of $j\ge b$ colours chosen at random from a \emph{fixed} ordered one-factorization of $G$. For every $K$, $\PP(\|A_{H_j}/j-\Pi\|>2j^{-\rho})=O(N^{-K})$, uniformly in the factorization.
\end{lemma}
\begin{proof}
This is the argument of Lemma~\ref{lem:OF62}; choosing the colours independently and conditioning on their number is done in the same way in the proof of \cite[Lemma~2.1]{Mira}. Let $\Pi_c$ be the colour classes and $\xi_c$ independent Bernoulli of parameter $j/g$. In $\E\tr(\sum(\xi_c-j/g)\Pi_c)^{2s}$ a word of colours contributes only if each letter occurs twice at least, and then at most $N(j/g)^{\sigma}$, $\sigma$ the number of distinct letters; the total is at most $C_sNj^s$. Conditioning on exactly $j$ colours costs at most $g+1$. Markov's inequality gives $\PP(\|A_{H_j}-\frac jgA_*\|>j^{2/3})=O(N^2j^{-s/3})$, and $\|A_*/g-\Pi\|\le N^{-\delta}$.
\end{proof}

\subsection{Concentration on the complete graph from degree $N^\kappa$}
The next proposition is \cite[Proposition~9.1]{OF} with the threshold $N^{1/200}$ lowered to $N^\kappa$. There the statement reads: uniformly for $b\le j\le d$, $\E_{\mu_j}|Z/z_j-1|\le C(j^{-3/2}+N^{-2})$, and for $2j\ge n$, $\E_{\mu_j}(Z/z_j-1)^2\le CN^{-3}$ and $\log z_j=\log(\pmk p^n)+\E_{\mu_j}\Lambda_G+O(N^{-3})$. We repeat the proof with the changes. (For bipartite regular graphs, the summability of $\E_{\mu_j}|Z/z_j-1|$ over the degrees is \cite[Proposition~B.1]{Mira}, with a different proof.) Here $p=j/d$, $b=\lceil N^\kappa\rceil$, $\bar\Lambda_j=\E_j\Lambda_G$.

\begin{proposition}\label{prop:conc}
Uniformly for $b\le j\le d$:
\begin{enumerate}
\item[(i)] $\E_j|Z/z_j-1|\le C(j^{-3/2}+N^{-2})$;
\item[(ii)] $|\log z_j-\log(\pmk p^n)-\bar\Lambda_j|\le C(j^{-3/2}+N^{-2})$;
\item[(iii)] for every fixed $c_1>0$ and $j\ge c_1N$: $\E_j(Z/z_j-1)^2\le CN^{-3}$ and $\log z_j=\log(\pmk p^n)+\bar\Lambda_j+O(N^{-3})$.
\end{enumerate}
\end{proposition}
\begin{proof}
For $j=d$ everything is trivial. Put $\zeta=Z/z_j$.

\emph{Dense degrees, $j\ge c_1N$.} Here $|B_{uv}|\le C/N$, so $\Lambda_G$ is bounded on all $j$-regular graphs (Lemma~\ref{lem:OF75}: each component of $F$ has at least as many edges as vertices). Let $D=\Lambda_G-\bar\Lambda_j$ and $\Upsilon=Z/(\pmk p^n\e^{\bar\Lambda_j})$. By Lemma~\ref{lem:OF53}, $\|V_G\|\le j^{2/3}/2$, hence $\|B_G\|\le j^{-1/3}/2$, outside an event of probability $\e^{-cN^{4/3}}$; on it Lemma~\ref{lem:zero} gives $\Upsilon=\e^{D+O(N^{-4})}$. Always $\Upsilon\le\e^{CN}$. Since $\E_jD=0$ and $\E_jD^2=O(N^{-3})$ (Lemma~\ref{lem:OF81}), $\E_j\Upsilon=1+O(N^{-3})$ and $\E_j(\Upsilon-1)^2=O(N^{-3})$. As $\zeta=\Upsilon/\E_j\Upsilon$, this is (iii). Taking $c_1=1/4$ gives (i) and (ii) for $j\ge N/4$.

\emph{Sparse degrees, $b\le j<N/4$.} Let $\alpha_j=z_j/(\pmk p^n\e^{\bar\Lambda_j})$ and call $G$ good if $\|B_G\|\le j^{-1/3}$. On good graphs $\log\zeta=D-\log\alpha_j+O(N^{-4})$. Since $\E_j\zeta=1$ we have $\E_j|\zeta-1|=2\E_j(1-\zeta)^+$, whence
\[
 \E_j|\zeta-1|\le2\bigl((\Var_{\mu_j}\Lambda_G)^{1/2}+\max(\log\alpha_j,0)+CN^{-4}+\mu_j(\text{not good})\bigr).
\]
By Lemmas~\ref{lem:OF81} and~\ref{lem:OF62} it suffices to bound $\log\alpha_j$ from above. Call $G$ \emph{exceptional} if $\|B_G\|>2j^{-1/3}$ or $|D|>1$, and let $\nu=\E_j[Z\ind_{\mathrm{exc}}]/z_j$. On the other graphs $Z\le\pmk p^n\e^{\bar\Lambda_j+CN^{-4}}(1+D+D^2)$, and the last factor is positive for all $D$; averaging, $(1-\nu)z_j\le\pmk p^n\e^{\bar\Lambda_j+CN^{-4}}(1+\Var\Lambda_G)$. So $\log\alpha_j\le CN^{-4}+\Var\Lambda_G+2\nu$ if $\nu\le\frac12$.

\emph{Bound for $\nu$.} The map $(G,M)\mapsto(G'=G\setminus M,M)$ is a bijection, and with $r(G')$ the proportion of perfect matchings $M$ of the complement $\bar G'$ for which $G'\cup M$ is exceptional,
\[
 \nu=\frac{\E_{j-1}[Z(\bar G')\,r(G')]}{\E_{j-1}Z(\bar G')}\le\Bigl(\frac{\E_{N-j}Z^2}{z_{N-j}^2}\Bigr)^{1/2}(\E_{j-1}r^2)^{1/2}\le(2\,\E_{j-1}r)^{1/2},
\]
by (iii) at the degree $N-j>3N/4$. Write $Y_H=NB_H$, so that $Y_G=(1-\frac1j)Y_{G'}-\frac{\mathbf J-I}j+\frac{A_M}{p}$, $pN\ge j$. Thus if $\|B_{G'}\|\le(j-1)^{-1/3}$ then $\|B_G\|\le(1-\frac1j)(j-1)^{-1/3}+\frac2j\le2j^{-1/3}$. With the graphs $F_i$ and the coefficients $c_i$ of degree $j$ of Lemma~\ref{lem:OF76}, $\inj(F_i,G)=\inj(F_i,G')+\mathrm{new}_i$, so $D=D'(G')+\varsigma+\sum c_i\,\mathrm{new}_i$, where $D'=\sum c_i(\inj(F_i,G')-\E_{j-1}\inj(F_i,\cdot))$ and $\varsigma=\sum c_i(\E_{j-1}-\E_j)\inj(F_i,\cdot)$. By Lemma~\ref{lem:OF61}, $\E_l\inj(F,\cdot)=(N)_v(l/d)^e(1+O(1/l))$, so $\varsigma=O(1/j)$. Hence
\[
 r(G')\le\ind_{\{\|B_{G'}\|>(j-1)^{-1/3}\}}+9D'^2+\sum_i(3|\mathcal I|c_i)^4\,\E_M\,\mathrm{new}_i^4 .
\]
Now $\E_{j-1}D'^2\le Cj^{-3}$ (Lemma~\ref{lem:OF81} at degree $j-1$), and $c_i^4\,\E_{j-1}\E_M\mathrm{new}_i^4\le Cj^{-4}$ (Lemma~\ref{lem:OF93}, where $2j<n$). With Lemma~\ref{lem:OF62}, $\E_{j-1}r\le C(N^{-4}+j^{-3})$, so $\nu\le C(j^{-3/2}+N^{-2})$. This proves (i).

(ii) On the event $\{$good, $|D|\le1$, $|\zeta-1|\le\frac12\}$, of probability $1-o(1)$, $|\log\alpha_j|\le|D|+2|\zeta-1|+CN^{-4}$. Average over this event.
\end{proof}

\subsection{Reference values}
By Lemma~\ref{lem:shape}, $\Lambda_H=NQ_N(1/j,h(H))$. Put $\Lambda^*_j=NQ_N(1/j,t^*(j)/N)$ and $\Lambda^K_j=NQ_N(1/j,t^K(j)/N)$, where $t^K$ is $t^*$ computed for the host $K_N$.

\begin{lemma}\label{lem:ref}
On $\Sf_j$, $\Lambda_H=\Lambda^*_j+O(\Delta(H))$. Let $y_j=\pmk p_j^ne^{\Lambda^K_j}/z_j$, $p_j=j/d$. For $b\le j\le d$, $|\log y_j|\le C(j^{-3/2}+N^{-2})$; hence $\sum_{b\le j\le d}|\log y_j|\to0$, and $|\log y_j|=O(N^{-3/2})$ if $j\ge c_0N/2$.
\end{lemma}
\begin{proof}
The first claim is clear since $Q_N$ is a bounded polynomial and $h_C=T_C/N$. By Proposition~\ref{prop:conc}(ii) it suffices that $\bar\Lambda_j-\Lambda^K_j=O(j^{-3/2})$, and this is at most $C\sum_{C\in\Cf}\E_j|T_C-t^K_C|$. Lemma~\ref{lem:OF81} gives $\Var_{\mu_j}T_C\le Cj^{-3}$ ($j<d$), and Lemma~\ref{lem:OF61} gives $\E_jT_C=\frac{(N)_v}{d^e}(1-\iota(\frac1j-\frac1d)+O(j^{-2}))=t^K_C+O(j^{-2})$, as $v\le e$. For $j=d$, $T_C=t^K_C$.
\end{proof}

\begin{lemma}\label{lem:ratio}
Let $\gamma=\log(Z(G)/z_g)$ and $r_j=z_je^{\gamma}$. Then $\gamma=O(N^{-\delta})$, and there are $\eps_j$ with $\eps_j\to0$ uniformly and $\sum_{b\le j\le g}\eps_j\to0$ such that for all $b\le j\le g$ and $H\in\Sf_j$ with $\|A_H/j-\Pi\|\le3j^{-\rho}$,
\[
 \Bigl|\log\frac{Z(H)}{r_j}\Bigr|\le\eps_j+C\Delta(H).
\]
\end{lemma}
\begin{proof}
Let $\Theta(j)=\Lambda^*_j-\Lambda^K_j=N\Phi(1/j)$, $\Phi(x)=Q_N(x,t^*(x)/N)-Q_N(x,t^K(x)/N)$. Since $|I_C/g^e-(N)_v/d^e|=O(N^{-\delta})$ and $t^*,t^K$ are bounded and affine in $x=1/j$, one finds $t^*-t^K=O(N^{-\delta})$, its derivative likewise, and $\Phi'(x)=O(N^{-1-\delta})$. Hence $\Theta(g)=O(N^{-\delta})$ and $|\Theta(j)-\Theta(g)|\le CN^{-\delta}/j$. At $j=g$, $t^*_C=T_C(G)$, so Lemma~\ref{lem:zero} gives $\gamma=\Theta(g)+\log y_g+O(N^{-4})$. For $H$ as in the statement, $\|B_H\|\le4j^{-\rho}$ and Lemma~\ref{lem:zero} gives
\[
 \log\frac{Z(H)}{r_j}=\log y_j+(\Lambda_H-\Lambda^*_j)+(\Theta(j)-\Theta(g))-\log y_g+O(N^{-4}).
\]
Take $\eps_j=|\log y_j|+|\log y_g|+CN^{-\delta}/j+CN^{-4}$ and use Lemma~\ref{lem:ref}; note $g|\log y_g|=O(N^{-1/2})$.
\end{proof}

\section{The mean deviation of the number of perfect matchings}\label{sec:deviation}

\begin{lemma}[Kahn--Lov\'asz, unpublished; Alon--Friedland \cite{AF}]\label{lem:bregman}
Every $j$-regular graph $H$ on $N=2n$ vertices has $Z(H)\le(j!)^{n/j}$.
\end{lemma}
\begin{proof}
A pair of perfect matchings determines injectively a permutation $s$ supported on $A_H$ (orient each cycle of the union of length $\ge4$ by following the first matching from its smallest vertex), so $Z(H)^2\le\per A_H$. It remains to prove $\per A_H\le(j!)^{N/j}$ (Br\'egman's inequality; here is the entropy proof of Radhakrishnan \cite{Rad}). Let $s$ be uniform among these permutations. For an ordering $\tau$ of the rows, by the chain rule $\log\per A_H=H(s)=\sum_iH(s(i)\mid s(i'),\ i'\text{ before }i\text{ in }\tau)\le\sum_i\E\log R_i$, where $R_i$ is the number of ones of row $i$ in columns not yet used. Average over a uniform $\tau$: for fixed $s$, the $j$ columns of row $i$ are used by $j$ rows, including row $i$, and $R_i$ is the number of these rows not preceding $i$, which is uniform on $\{1,\dots,j\}$.
\end{proof}

The next proposition extends to the factors of $G$ the statement of \cite[Proposition~9.1]{OF}, in summed form, whose bipartite analogue is \cite[Proposition~B.1]{Mira}. Viewing a graph as a sparser graph plus one matching, as we do for $j\le g/2$, also occurs in \cite[Appendix~B]{Mira}.

\begin{proposition}\label{prop:M}
Let $z^*_j=\E_{\nu_j}Z$ and $e_j=\E_{\nu_j}|Z/z^*_j-1|$. Then $\sum_{b\le j\le g}\bigl(e_j+|z^*_j/r_j-1|\bigr)\to0$.
\end{proposition}
\begin{proof}
For $j=g$, $\Sf_g=\{G\}$ and there is nothing to prove. Call $H\in\Sf_j$ \emph{exceptional} if $\|A_H/j-\Pi\|>3j^{-\rho}$ or $\Delta(H)>c_2$, where $c_2>0$ is a small constant. By Lemma~\ref{lem:norm} and \eqref{eq:D}, $\nu_j(\mathrm{exc})\le C\e^{-j^\omega}$. On the other factors Lemma~\ref{lem:ratio} gives $|Z/r_j-1|\le C(\eps_j+\Delta)$. Hence
\begin{equation}\label{eq:M1}
\begin{gathered}
 \E_{\nu_j}[\ind_{\mathrm{ne}}Z]=r_j\bigl(1+O(\eps_j+j^{-1-\omega}+\e^{-j^\omega})\bigr),\\
 \E_{\nu_j}\bigl[\ind_{\mathrm{ne}}|Z/r_j-1|\bigr]=O(\eps_j+j^{-1-\omega}),
\end{gathered}
\end{equation}
where ne means non-exceptional. Let $\mathsf n_j=\E_{\nu_j}[\ind_{\mathrm{exc}}Z]/z^*_j$. Then $z^*_j(1-\mathsf n_j)=\E[\ind_{\mathrm{ne}}Z]$ and
\[
 e_j\le\Bigl|\frac{r_j}{z^*_j}-1\Bigr|+\frac{r_j}{z^*_j}\E\Bigl[\ind_{\mathrm{ne}}\Bigl|\frac Z{r_j}-1\Bigr|\Bigr]+\mathsf n_j+\nu_j(\mathrm{exc}),
\]
so it suffices to show that $\sum\mathsf n_j\to0$.

\emph{Degrees $j>g/2$.} Here $\Lambda^K_j=O(1)$, so $r_j\ge N^{-C}(j/\e)^n$, while $Z\le(j!)^{n/j}\le N^C(j/\e)^n$. Hence $Z/r_j\le N^C$. As $z^*_j\ge r_j/2$ by \eqref{eq:M1}, $\mathsf n_j\le N^C\e^{-j^\omega}$.

\emph{Degrees $b\le j\le g/2$.} The map $(H,M)\mapsto(H'=H\setminus M,M)$ gives $|\Sf_j|z^*_j=\sum_{H'\in\Sf_{j-1}}Z(G\setminus H')$ and
\[
 \mathsf n_j=\frac{\E_{\nu_{j-1}}[Z(G\setminus H')\,r(H')]}{\E_{\nu_{j-1}}Z(G\setminus H')},
\]
where $r(H')$ is the proportion of perfect matchings $M$ of $G\setminus H'$ with $H'\cup M$ exceptional. Call $H'$ good if $\|A_{H'}/(j-1)-\Pi\|\le(j-1)^{-\rho}$; then $\nu_{j-1}(\text{bad})\le C\e^{-(j-1)^\omega}$. For good $H'$ the graph $G\setminus H'$ has degree $h=g-j+1\ge g/2$ and $\|A_{G\setminus H'}/h-\Pi\|=O(N^{-\rho})$, so it lies in $\Hcl_N(c_0/2,\rho/2)$. By Proposition~\ref{prop:counts} with $k=1$, $Z(G\setminus H')=\pmk(h/N)^n\e^{O(1)}$, from above and below. For arbitrary $H'$, $Z\le(h!)^{n/h}\le N^C\pmk(h/N)^n$. Therefore $\mathsf n_j\le C\,\E[\ind_{\mathrm{good}}r(H')]+N^C\nu_{j-1}(\text{bad})$.

For good $H'$, $\|A_{H'\cup M}/j-\Pi\|\le(j-1)^{-\rho}+2/j\le3j^{-\rho}$. Also $T_C(H'\cup M)=T_C(H')(1-1/j)^{e}+\mathrm{new}_C/j^{e}$, where $\mathrm{new}_C$ counts the injections of $C$ into $H'\cup M$ using $M$, and $t^*_C(j)-t^*_C(j-1)=O(j^{-2})$; hence
\[
 \Delta(H'\cup M)\le 2\,\Delta(H')+\frac Cj+\sum_{C\in\Cf}\frac{\mathrm{new}_C}{j^{e(C)}} .
\]
So $H'\cup M$ can be exceptional only if $\Delta(H')>c_2/4$ (probability $\e^{-cj^\omega}$) or some $\mathrm{new}_C/j^{e}$ exceeds a constant. It suffices that $\E[\ind_{\mathrm{good}}\E_M\mathrm{new}_C^4]\le Cj^{4(e-1)}$. Expand in four injections, with union $\mathsf U$; let $S_M$ be its edges taken in $M$ and $S_o$ the others. By Lemma~\ref{lem:presence} applied to the host $G\setminus H'$ with $k=1$, $\PP(S_M\subset M\mid H')\le(C/N)^{|S_M|}$; by the same lemma on $G$, $\nu_{j-1}(S_o\subset H')\le(Cj/N)^{|S_o|}$. Every component of $\mathsf U$ has at least as many edges as vertices, and $|S_o|\le4(e-1)$ since each copy has an edge in $M$. So the sum is at most $C\,N^{v(\mathsf U)-|\mathsf U|}j^{|S_o|}\le Cj^{4(e-1)}$. Markov's inequality gives $\E[\ind_{\mathrm{good}}r]\le Cj^{-4}$, hence $\mathsf n_j\le C'j^{-4}$ for large $N$.
\end{proof}

\section{Assembly: proof of part (i)}\label{sec:entropy}

Let
\[
 R_*=P_b\prod_{b<j\le g}r_j=P_g\,\e^{(g-b)\gamma}.
\]
Since $b\gamma\to0$ and $\gamma\to0$, $R_*=(1+o(1))P_g(Z(G)/z_g)^{g-1}$; we must show $\Col(G)=(1+o(1))R_*$. Let $X_j(H)=Z(H)/r_j$.

\emph{The beginning of the process.} If $H$ is $G$ minus $i\le2b$ disjoint perfect matchings, then $Z(H)=r_{g-i}(1+O(\eps_{g-i}+i/N))$: the norm is $O(N^{-\delta})$, $\inj(C,H)$ differs from $I_C$ by $O(iNg^{v-2})$, so $\Delta(H)=O(i/N)$; apply Lemma~\ref{lem:ratio}. Since $b^2/N\to0$,
\begin{equation}\label{eq:init}
 C_b(G)=(1+o(1))\prod_{g-b<l\le g}r_l,\qquad C_{2b}(G)=(1+o(1))\prod_{g-2b<l\le g}r_l.
\end{equation}

\subsection{Lower bound}
Let $\Qlaw$ be the law of the process which starts from $G_g=G$ and removes a uniform perfect matching at each step, down to degree $b$. Then $\Col(G)/R_*=\E_{\Qlaw}\bigl[f_b(G_b)\prod_{b<j\le g}X_j(G_j)\bigr]$, a failed process contributing $0$. The comparison of consecutive degrees in the second and third points below is the thinning of marked incidences of \cite[Appendix~B]{Mira}, written as a coupling as in \cite[Lemma~10.1]{OF}; the conclusion corresponds to \cite[Section~5.2]{Mira}.
\begin{itemize}
\item By \eqref{eq:init} the first $b$ matchings have density $1+o(1)$ with respect to a uniform $b$-tuple of disjoint matchings. So $\prod_{j>g-b}X_j\to1$, and, their union having density proportional to $f_b$ with respect to $\nu_b$, \eqref{eq:B1} shows that the law of $G_{g-b}$ is within $o(1)$ in total variation of $\nu_{g-b}$.
\item Starting from $H\sim\nu_j$ and removing a uniform matching $M$ of $H$ gives a law of $H\setminus M$ within $(e_j+e_{g-j+1})/2$ of $\nu_{j-1}$: the law of $(H,M)$ has density $z^*_j/Z(H)$ with respect to the uniform law on pairs, which gives $e_j/2$; and the second marginal of the uniform law on pairs has density proportional to $Z(G\setminus H')$, where $G\setminus H'\sim\nu_{g-j+1}$, which gives $e_{g-j+1}/2$.
\item Hence, by successive maximal couplings and Proposition~\ref{prop:M}, we can construct $H_j\sim\nu_j$ with $\PP(\exists j\in[b,g-b]:G_j\ne H_j)=o(1)$.
\item By Proposition~\ref{prop:M} and \eqref{eq:M1}, $\sum_{b<j\le g-b}\E\min(1,|X_j(H_j)-1|)\to0$; and $f_b(G_b)\to1$ in probability by \eqref{eq:B1}.
\end{itemize}
So the nonnegative integrand tends to $1$ in probability, and $\Col(G)\ge(1-o(1))R_*$. In particular $G$ has a one-factorization.

\subsection{Upper bound}
Let $\U$ be the uniform law on ordered one-factorizations of $G$, $G_J$ the union of the colours in $J$ and $D_j=\KL(\mathrm{law}_{\U}(G_J)\,\|\,\nu_j)$, which by symmetry of the colours depends only on $j=|J|$. Let $\mathsf D=\max_{b\le j\le g-b}D_j$ and $v=\log(\Col(G)/R_*)\ge-o(1)$. In what follows $o(1)(1+\mathsf D)$ denotes a quantity bounded by $\eps_N(1+\mathsf D)$, $\eps_N\to0$.

\emph{($\alpha$) One colour.} For $b<j\le g-b$, $|J|=j$ and $\lambda=j^{1+\omega}$,
\begin{equation}\label{eq:alpha}
 \E_{\U}\log X_j(G_J)\le\eps_j+\frac{D_j+C}{\lambda}+O(N^{-8}).
\end{equation}
On $\mathcal G=\{\|A_{G_J}/j-\Pi\|\le2j^{-\rho}\}$ Lemma~\ref{lem:ratio} gives $\log X_j\le\eps_j+C\Delta$, and by \eqref{eq:dv} and Proposition~\ref{prop:motifs}, $C\,\E_{\U}\Delta\le(D_j+\log\E_{\nu_j}\e^{C\lambda\Delta})/\lambda\le(D_j+C')/\lambda$. Off $\mathcal G$, $\log X_j\le CN\log N$, and $\U(\mathcal G^c)=O(N^{-10})$ by Lemma~\ref{lem:colours}. Summing \eqref{eq:alpha} over $j$ gives $o(1)(1+\mathsf D)$.

\emph{($\beta$) Blocks.} Paying for the last steps by early blocks, using the symmetry of the colours, is an idea of \cite{Mira}; the use of two disjoint blocks comes from \cite{OF} (see Section~\ref{ss:origin}). By \eqref{eq:dv} with $h=2\log f_b$ and \eqref{eq:B1}, for $|J|=b$: $\E_{\U}\log f_b(G_J)\le(D_b+\log\E_{\nu_b}f_b^2)/2\le\mathsf D/2+o(1)$. Let $\mathsf T$ be the relative entropy of the law under $\U$ of the first $2b$ matchings from the uniform law on $2b$-tuples of disjoint matchings, and $F_1,F_2$ the two blocks. By symmetry, \eqref{eq:dv} and Proposition~\ref{prop:two},
\[
 2\,\E_{\U}\log f_b(G_J)=\E_{\U}\log f_b(F_1)f_b(F_2)\le\mathsf T+o(1).
\]

\emph{($\gamma$) First reading.} Let $b\le j\le g-b$, $|J|=j$. With $H(\cdot)$ the entropy under $\U$,
\[
 \log\Col(G)=H(\U)\le H(G_J)+H(\text{colours of }J\mid G_J)+H(\text{other colours}\mid G_J),
\]
and $H(G_J)=\log|\Sf_j|-D_j$. Reveal the colours of $J$ one at a time until $b$ remain: each step costs at most $\E\log Z(\text{current graph})$, the rest at most $\E\log\Col$. Do the same with the other $g-j$ colours. A current graph of degree $l$ has the law of $G_I$, $|I|=l$. Hence
\[
 \log\Col(G)\le\log|\Sf_j|-D_j+\sum_{b<l\le j}\E\log Z(G_{(l)})+\sum_{b<l\le g-j}\E\log Z(G_{(l)})+2\log P_b+2\,\E\log f_b .
\]
From $|\Sf_l|z^*_l=|\Sf_{l-1}|z^*_{g-l+1}$ and Proposition~\ref{prop:M}, $|\Sf_j|=(1+o(1))|\Sf_b|\prod_{b<l\le j}r_{g-l+1}/r_l$. Since $|\Sf_b|P_b=(1+o(1))C_b(G)$ (Section~\ref{sec:blocks}) and by \eqref{eq:init}, the main terms add up to $\log R_*+o(1)$. With \eqref{eq:alpha},
\begin{equation}\label{eq:g}
 v+D_j\le2\,\E_{\U}\log f_b+o(1)(1+\mathsf D)\le\mathsf T+o(1)(1+\mathsf D).
\end{equation}

\emph{($\delta$) Second reading.} Reveal first the first $2b$ matchings (entropy at most $\log C_{2b}(G)-\mathsf T$), then the remaining colours one at a time until $b$ remain. By \eqref{eq:init} the main terms are again $\log R_*$, so
\begin{equation}\label{eq:d}
 v+\mathsf T\le\E_{\U}\log f_b+o(1)(1+\mathsf D)\le\mathsf D/2+o(1)(1+\mathsf D).
\end{equation}

\emph{Conclusion.} Take $j$ with $D_j=\mathsf D$ in \eqref{eq:g} and add \eqref{eq:d}: $2v+\mathsf D\le\mathsf D/2+o(1)(1+\mathsf D)$. Since $v\ge-o(1)$, we get $\mathsf D=o(1)$, and then $v\le o(1)$. This proves Theorem~\ref{thm:main}(i), and $\mathsf D=o(1)$ is Corollary~\ref{cor:union}.\qed
The conclusion of Corollary~\ref{cor:union} holds in fact for every fixed $\kappa>0$, since increasing $\kappa$ only narrows the range of $|J|$.

\section{The number of perfect matchings: proof of part (ii)}\label{sec:matchings}

This is the case $\Pp(x)=x$ ($k=1$, $d_0=1$) of Section~\ref{sec:counting}, where every configuration is a perfect matching: $Z(G)=g^nI_*$. For $||x|-1|\le r_0$ and $s=x^{-2}$, the identity \eqref{eq:ident} reads
\[
 \E_\eta\prod_v(x+\eta_v)=x^N\det(I+sR)^{-1/2}\,\Xi(s),\qquad\Xi(s)=\E_{\Sigma_s}\prod_v\bigl(1+U(\eta_v)\bigr),
\]
where (this is the identity of Divoux and Wang \cite{DW}, as in Section~\ref{sec:counting}) $\Sigma_s=(I+sR)^{-1}sR$ and $U(y)=(1+y)\e^{-y+y^2/2}-1=\frac{y^3}3-\frac{y^4}4+\cdots$.

\emph{Evaluation of $\Xi$.} By \eqref{eq:star}, the sets of $t\ge\lceil4/\delta\rceil$ vertices contribute $O(N^{-3/2})$; for $3\le t<\lceil4/\delta\rceil$, $\mu_t=O(1/N)$ and the contribution is $O(N^tN^{-3t/2})$. So $\Xi=1+S_1+S_2+O(N^{-3/2})$, $S_1,S_2$ being the sums over one and two vertices. Let $\sigma_v^2=(\Sigma_s)_{vv}$ and $c_{vu}=(\Sigma_s)_{vu}=O(1/N)$. Since $R_{vv}=-1/N$, $(R^2)_{vv}=q/N$ and $(R^l)_{vv}=O(N^{-1-\delta})$ for $l\ge3$, we have $\sigma_v^2=-\frac sN(1+sq)+O(N^{-1-\delta})$. By Wick's formula $\E U(\eta_v)=-\frac34\sigma_v^4+O(\sigma_v^6)$, so
\[
 S_1=-\frac{3s^2(1+sq)^2}{4N}+o(1/N).
\]
For $v\ne u$, $\E U(\eta_v)U(\eta_u)=\sigma_v^2\sigma_u^2c_{vu}+\frac23c_{vu}^3+O(N^{-4})$, and $S_2$ is half the sum over ordered pairs. In the first term $\sum_{u\ne v}c_{vu}=-\sigma_v^2$ (row sums vanish) and the $\sigma_u^2$ are constant up to $O(N^{-1-\delta})$, so its total is $o(1/N)$. In the second, $c_{vu}=sR_{vu}-s^2(R^2)_{vu}+O(N^{-1-\delta})$ and $\sum_{v,u}|(R^2)_{vu}|\le N\|R^2\|_{\mathrm F}=O(N^{1-\delta})$, so $\sum c_{vu}^3=s^3\sum_{v\ne u}R_{vu}^3+o(1/N)$. As $R_{vu}$ is $q/N$ on edges and $-1/N$ on non-edges, $\sum_{v\ne u}R_{vu}^3=q(q-1)/N+O(N^{-2})$. Hence $S_2=\frac{s^3q(q-1)}{3N}+o(1/N)$. Since $s=1+O(r_0)$,
\[
 \log\Xi(s)=-\frac{3(1+q)^2}{4N}+\frac{q(q-1)}{3N}+o(1/N).
\]

\emph{The integral in $x$.} By part (vi) of the proof of Proposition~\ref{prop:gauss}, $||x|-1|>r_0$ is negligible. Under the weight proportional to $x^N\e^{-Nx^2/2}$, $T=x^2$ has the Gamma law of shape $(N+1)/2$ and rate $N/2$, so $\E T-1=1/N$ and $\E(T-1)^2=2/N+O(N^{-2})$. The logarithm of $\det(I+sR)^{-1/2}$, $s=1/T$, is
\[
 \phi(T)=\frac1{2T}+\frac q{4T^2}+\mathcal T(1/T),\qquad\mathcal T(s)=\sum_{l\ge3}\frac{(-s)^l\tr R^l}{2l},
\]
and $\mathcal T$ and its derivatives are $O(N^{-\delta})$. So $\E\e^{\phi(T)}=\e^{\phi(1)}\bigl(1+(\phi'+\phi''+\phi'^2)(1)/N+o(1/N)\bigr)$ with $\phi'+\phi''+\phi'^2=(3+6q+q^2)/4+o(1)$. Now $g^nI_0=\pmk(g/N)^n$, and
\[
 \frac{3+6q+q^2}4-\frac{3(1+q)^2}4+\frac{q(q-1)}3=-\frac{q^2+2q}6 .
\]
This is (ii).\qed

\section{The explicit formula: proof of part (iii)}\label{sec:explicit}

\subsection{$Z(G)$ in terms of $\gamma_*$}
We have $M_*=-R-(I-\Pi)/(N-1)$, and the two terms commute. Then $\tr M_*^3=-\tr R^3-3\tr R^2/(N-1)+o(1/N)$, the corrections for $l\ge4$ are $o(1/N)$ in total, and $\tr R^2=q$. Hence $\sum_{l\ge3}\tr M_*^l/(2l)=\mathcal T(1)-q/(2N)+o(1/N)$. Let
\[
 B(j)=c\,\frac{W(j)}{W(j-1)},
\]
with $W(0)=1$. By Stirling's formula, for $g\ge c_0N$,
\[
 \log B(g)=\log c+n\log g-n+\frac{1+q}4+\frac{(1+q)^2}{12N}+O(N^{-2}).
\]
Comparing with (ii), and using $\log\pmk=n\log N-n+\frac12\log2-\frac1{12N}+O(N^{-2})$, one finds
\begin{equation}\label{eq:ZB}
 Z(G)=B(g)\exp\Bigl(-\frac1{6N}+\gamma_*+o(1/N)\Bigr).
\end{equation}

\subsection{The dense reference values}
\cite[Lemma~13.1]{OF} states: for $n\le j\le d$, with $p=j/d$ and $\kappa_j=(1-p)/p$, uniformly, $\log z_j=\log(\pmk p^n)+\frac{\kappa_j}4+\frac{5\kappa_j+\kappa_j^2}{12N}+o(N^{-1})$. We need it for $j\ge c_0N$; the proof is the same, and we give it.

\begin{lemma}\label{lem:dense}
The formula of \cite[Lemma~13.1]{OF} holds uniformly for $c_0N\le j\le d$.
\end{lemma}
\begin{proof}
Write $\kappa'=d/j-1$ (bounded). By Proposition~\ref{prop:conc}(iii), $\log z_j=\log(\pmk p^n)+\E_j\Lambda_G+O(N^{-3})$; all expectations are under $\mu_j$, $B=B_G$. Let $\ell_k=[z^k]\log R_B(z)$. We claim that, up to order $L$,
\begin{equation}\label{eq:rook}
 \sum_{k\le L}z^k\,\E\ell_k=\frac{\kappa'z^2}4+\frac1N\Bigl(-\frac{\kappa'z^2}4+\frac{\kappa'(\kappa'-1)z^3}3-\frac{\kappa'^2z^4}2\Bigr)+o(1/N).
\end{equation}
By M\"obius inversion and the exponential formula, $\ell_k$ is a sum over connected quotient multigraphs with $k$ edges (proof of Lemma~\ref{lem:OF75}). The partitions into pairs give cycles, of total $(-1)^k\tr B^k/(2k)$. Each row of $NB$ has $j$ entries $\kappa'$ and $d-j$ entries $-1$, so $\tr B^2=(1-1/N)\kappa'$ exactly. For $k\ge3$ the sum over distinct vertices of a cycle has expectation $o(1/N)$: expand $\prod(A_e/p-1)$ and use Lemma~\ref{lem:OF61}; the terms of order zero and one, which involve at most two edges, are annihilated by the centring, and the remainder is $O(N^{-2})$. Every other term has at most $k-1$ distinct vertex labels, and only those with exactly $k-1$ matter at order $1/N$. To leading order the edge variables are then independent (Lemma~\ref{lem:OF61}), so each edge occurs at least twice; connectedness on $k-1$ vertices needs $k-2$ distinct edges, so $k\le4$. For $k=3$, the triple edge: $4$ partitions, multiplier $4$, contribution $\frac{4\cdot4}{2^33!}\sum_{x,y}B_{xy}^3=\frac{\kappa'(\kappa'-1)}{3N}+O(N^{-2})$. For $k=4$, the path of two doubled edges: from the $4$-cycle, by identifying one of the two pairs of opposite vertices, $2\cdot\frac18\cdot\frac{\kappa'^2}N$; from the partitions into blocks of sizes $4,2,2$ (there are $3\cdot2^4$, with multiplier $-6$), $-\frac34\sum_x(\sum_yB_{xy}^2)^2=-\frac{3\kappa'^2}{4N}+O(N^{-2})$. This proves \eqref{eq:rook}.

By the identity $\Wp_G(t)=\E_X\exp\ell(t/X)$, $\ell=\sum\ell_kz^k$ (proof of Lemma~\ref{lem:zero}), and $\E X^{-a}=1+a^2/N+O(N^{-2})$, we get coefficientwise
\[
 \log\Wp_G(t)=\ell(t)+\frac1N\bigl\{(t\partial_t)^2\ell+(t\partial_t\ell)^2\bigr\}(t)+O(N^{-2}).
\]
The $\ell_k$ are bounded and $\ell_2$ is deterministic. For $k\ge3$, $\E\ell_k^2\to0$: the terms of $\ell_k$ with at most $k-1$ labels are $O(1/N)$ surely, and the square of the sum over $k$-cycles has vanishing expectation by Lemma~\ref{lem:OF61}, applied to two disjoint copies, pairs sharing a vertex being a proportion $O(1/N)$. So the expectation of the braces is $\kappa't^2+\kappa'^2t^4/4+o(1)$. Adding \eqref{eq:rook} and putting $t=1$ gives $\E\Lambda_G=\frac{\kappa'}4+\frac{5\kappa'+\kappa'^2}{12N}+o(1/N)$.
\end{proof}

By Stirling's formula the right side equals $\log B(j)-\frac1{6N}+o(1/N)$. So
\begin{equation}\label{eq:zB}
 z_j=B(j)\exp\Bigl(-\frac1{6N}+o(1/N)\Bigr)\qquad\text{uniformly for }c_0N\le j\le d.
\end{equation}

\subsection{Conclusion}
By \eqref{eq:ZB} and \eqref{eq:zB}, $\gamma=\log(Z(G)/z_g)=\gamma_*+o(1/N)$, so (i) gives $\Col(G)=(1+o(1))P_g\e^{(g-1)\gamma_*}$. Lemma~\ref{lem:OFprod} reads $P_d=(1+o(1))\,c^{d-1}W(d)\,\e^{-d/(6N)}$, because $c^{N-2}=2^{n-1}\e^{n/2-1/2}$, $W(d)=(d!^2/d^d)^n$ and $d/(6N)\to1/6$. Dividing by $\prod_{g<j\le d}z_j$, evaluated by \eqref{eq:zB} (the errors add up to $o(1)$), gives
\[
 P_g=(1+o(1))\,c^{g-1}W(g)\,\e^{-g/(6N)} .
\]
This proves (iii).\qed

\section{Typical regular graphs: proof of Theorem~\ref{thm:typical}}\label{sec:typical}

This section does not use Sections~\ref{sec:poly}--\ref{sec:explicit}; its only inputs are Lemmas~\ref{lem:OF41}, \ref{lem:OFprod} and~\ref{lem:OF91}. Here $b=\lfloor N^{1/200}\rfloor$, $d=N-1$, $\mathcal R_j$ is the set of $j$-regular graphs on $[N]$, $\mu_j$ the uniform law on it, $G^c$ the complement of $G$, $f_j(G)=\Col(G)/P_j$ and $e_j=\E_{\mu_j}|Z/z_j-1|$.

\subsection{An exact identity}
Count the pairs $(H,M)$ with $H\in\mathcal R_j$ and $M$ a perfect matching of $H$. Their number is $|\mathcal R_j|z_j$. The map $(H,M)\mapsto(H'=H\setminus M,M)$ sends them bijectively to the pairs with $H'\in\mathcal R_{j-1}$ and $M$ a perfect matching of the complement of $H'$. Since complementation maps $\mathcal R_{j-1}$ onto $\mathcal R_{N-j}$, we get $|\mathcal R_j|z_j=|\mathcal R_{j-1}|z_{N-j}$. By induction on $g$, starting from $|\mathcal R_0|=1$,
\[
 |\mathcal R_g|\,P_g\,P_{d-g}=P_d\qquad(0\le g\le d).
\]
(The analogue of this identity for bipartite graphs, and the cutting of a factorization into two complementary parts, are used in \cite[Lemma~2.2 and Section~5]{Mira}.)
A one-factorization of $K_N$ is the same as a choice of the union $G\in\mathcal R_g$ of its first $g$ colours, a one-factorization of $G$ and one of $G^c$. So $\sum_{G\in\mathcal R_g}\Col(G)\Col(G^c)=\Col(K_N)$, and therefore
\begin{equation}\label{eq:pair}
 \E_{\mu_g}\bigl[f_g(G)\,f_{d-g}(G^c)\bigr]=\frac{\Col(K_N)}{P_d}=1+o(1),
\end{equation}
by Lemma~\ref{lem:OFprod}.

\subsection{A lower bound for each factor}
Define functions $h_j$ on $\mathcal R_j$, $j\ge b$, by $h_b(G)=\min(1,f_b(G))$ and, for $j>b$,
\[
 h_j(G)=w_j(G)\,\frac1{Z(G)}\sum_Mh_{j-1}(G\setminus M),\qquad w_j(G)=\max\Bigl(0,\,1-\Bigl|\frac{Z(G)}{z_j}-1\Bigr|\Bigr),
\]
the sum over the perfect matchings $M$ of $G$, with $h_j(G)=0$ if $Z(G)=0$. Then $0\le h_j\le1$. Also $h_j\le f_j$: by induction, since $w_j\le Z/z_j$, $\Col(G)=\sum_M\Col(G\setminus M)$ and $P_j=P_{j-1}z_j$.

The next lemma compares consecutive degrees, with the same count of marked incidences and the same two losses at each degree as in \cite[Appendix~B]{Mira}.

\begin{lemma}\label{lem:back}
$\E_{\mu_j}h_j=1-o(1)$ uniformly for $b\le j\le d-b$.
\end{lemma}
\begin{proof}
Let $b<j\le d-b$, and let $T_j(H')$ be the probability of obtaining $H'$ by removing from $G\sim\mu_j$ a uniform perfect matching of $G$ (nothing is obtained if $Z(G)=0$). Since $1-w_j\le|Z/z_j-1|$ and $0\le h_{j-1}\le1$,
\[
 \E_{\mu_j}h_j\ge\sum_{H'}T_j(H')\,h_{j-1}(H')-e_j .
\]
Let $\tau$ be the law of $H\setminus M$ for a uniform pair $(H,M)$ as above. Then $\sum_{H'}|T_j(H')-\tau(H')|\le e_j$: compare the two laws pair by pair, a pair having probability $1/(|\mathcal R_j|Z(H))$ in the first and $1/(|\mathcal R_j|z_j)$ in the second. By the bijection above, $\tau(H')=\mu_{j-1}(H')\,Z(H'^c)/z_{N-j}$, so $\sum_{H'}|\tau(H')-\mu_{j-1}(H')|=e_{N-j}$. Hence
\[
 \E_{\mu_j}h_j\ge\E_{\mu_{j-1}}h_{j-1}-2e_j-e_{N-j}.
\]
Sum from $b+1$ to $j$. All indices $i$ and $N-i$ which occur lie in $[b,d-b]$, so
\[
 \E_{\mu_j}h_j\ge\E_{\mu_b}\min(1,f_b)-3\sum_{b\le i\le d-b}e_i .
\]
The last sum tends to $0$ (Lemma~\ref{lem:OF91}), and $\E_{\mu_b}\min(1,f_b)\ge1-\E_{\mu_b}|f_b-1|=1-o(1)$ by Lemma~\ref{lem:OF41}.
\end{proof}

\subsection{Conclusion}
\begin{proof}[Proof of Theorem~\ref{thm:typical}]
Let $b\le g\le d-b$ and $G\sim\mu_g$, so that $G^c\sim\mu_{d-g}$. Put $f=f_g(G)$, $f'=f_{d-g}(G^c)$, $h=h_g(G)$, $h'=h_{d-g}(G^c)$. Then $0\le h\le\min(1,f)$, $0\le h'\le\min(1,f')$, and by Lemma~\ref{lem:back} there is $\eta_N\to0$, not depending on $g$, with $\E h,\E h'\ge1-\eta_N$ and, by \eqref{eq:pair}, $\E ff'\le1+\eta_N$. Since $(1-h)(1-h')\ge0$, $\E hh'\ge1-2\eta_N$; hence the nonnegative variable $ff'-hh'$ has expectation at most $3\eta_N$. Let $0<\eps\le1$. If $f<1-\eps$ then $1-h>\eps$, an event of probability at most $\eta_N/\eps$. If $f>1+\eps$ then $ff'-hh'\ge(f-h)h'\ge\eps h'$, so either $h'<1/2$, of probability at most $2\eta_N$, or $ff'-hh'\ge\eps/2$, of probability at most $6\eta_N/\eps$. Therefore $\PP(|f-1|>\eps)\le9\eta_N/\eps$.
\end{proof}

\subsection{The mean for small degrees}
We justify a fact used in the introduction: if $g=o(N^{1/3})$ then $\E_{\mu_g}\Col=(1+o(1))P_g$. This is the computation in the proof of \cite[Lemma~3.3]{OF}. By \cite[Lemma~3.1]{OF}, the number of perfect matchings of the complement of an $i$-regular graph on $[N]$ is $\pmk\exp(-i/2+O(i^2/N))$, uniformly for such $i$. Choosing $g$ disjoint matchings one at a time, their number of ordered choices is $C_g=\pmk^g\exp(-g(g-1)/4+O(g^3/N))$. By the identity of the first subsection, $|\mathcal R_g|P_g=P_d/P_{d-g}=\prod_{i=1}^{g}z_{N-i}$, and $z_{N-i}$ is the mean number of perfect matchings in the complement of an $(i-1)$-regular graph; so $|\mathcal R_g|P_g$ has the same expression. Hence $\E_{\mu_g}\Col=C_g/|\mathcal R_g|=(1+o(1))P_g$. Together with \cite[Theorem~1.2]{Portier} this gives Theorem~\ref{thm:typical} for $g\le N^{1/10}$.

\subsection{Agreement with Theorem~\ref{thm:main}}
Let $c_0N\le g\le N-1-b$. A uniform $g$-regular graph lies in $\Hcl_N(c_0,\delta)$ with probability $1-o(1)$ (Section~\ref{ss:examples}), and by Proposition~\ref{prop:conc}(iii), $\E_{\mu_g}(Z/z_g-1)^2\le CN^{-3}$, so that $(g-1)(Z/z_g-1)\to0$ in probability. Hence the factor $(Z(G)/z_g)^{g-1}$ of Theorem~\ref{thm:main}(i) is $1+o(1)$ for typical $G$, and Theorem~\ref{thm:main}(i) gives $\Col(G)=(1+o(1))P_g$, as Theorem~\ref{thm:typical} does. The two arguments use results of \cite{OF} but are otherwise different. In this range Theorem~\ref{thm:main}(iii) and Section~\ref{sec:explicit} give in addition the explicit value $P_g=(1+o(1))\,c^{\,g-1}W(g)\,\e^{-g/(6N)}$; this value of $P_g$ is obtained within the proof of part~(iii) and is not stated separately in Lean, and for $g=o(N)$ we give none.

\section{Numerical checks}\label{sec:numerics}

The following computations test formula (iii) at small sizes. They are no evidence for the asymptotic statement beyond that, and were run by the authoring tools, not independently. The scripts and their raw outputs are in the folder \texttt{scripts} distributed with this article. Let $\mathrm{err}=\log\Col(G)-\log F(G)$, where $F(G)$ is the main term of (iii) and $\gamma_*$ is computed from eigenvalues in floating point. Counts are exact for small cases and otherwise estimated by unbiased sequential importance sampling (the last four degrees counted exactly); standard errors are statistical. On $18$ hosts with $(N,g)=(12,6),(12,8),(14,7)$ the estimator agreed with the exact count within $1.5$ standard errors.

\emph{Complete graph} (exact values from \cite{OEIS}):
\begin{center}
\begin{tabular}{lcccccc}
\toprule
$N$&4&6&8&10&12&14\\
\midrule
err&$+0.162$&$-0.245$&$+0.118$&$-0.0348$&$-0.0062$&$-0.0081$\\
\bottomrule
\end{tabular}
\end{center}

\emph{Variation between hosts.} A regression of $\log\Col$ on $(g-1)\gamma_*$, with one intercept per $(N,g)$, $14\le N\le24$, over $33$ random, circulant and doubled Paley hosts, gives the slope $1.01$ (bootstrap 95\% interval $[0.75,1.09]$); the predicted value is $1$.

The same regression on $(g-1)\log Z(G)$, over the same $33$ hosts, gives the slope $0.937$, with 95\% interval $[0.924,0.995]$. \emph{This interval does not contain the value $1$ predicted by part~(i): at these sizes the data deviate from it.} The deviation is not due to nearly bipartite hosts, which are not among the $33$ (adding them lowers the slope to $0.877$ $[0.845,0.916]$). About half of it comes from one host, the random circulant with $(N,g)=(20,10)$, which has the largest norm $\|R\|$ in the sample ($0.585$). Keeping only the $32$ hosts with $\|R\|\le0.55$ gives $0.968$ $[0.906,1.005]$; this threshold was chosen after seeing the data, and over the $24$ random hosts alone the slope is $0.957$ $[0.911,1.007]$. As to size, the two regressions differ by $g-1$ times the error in part~(ii), and the largest value of $(g-1)|\mathrm{error}|$ in a group with $g=N/2$ lies between $0.066$ and $0.17$, whereas the deviation of the slope amounts to about $0.05$ over the range of the group $(20,10)$. So the deviation is of the order of the finite size terms observed. The theorem gives no rate for its $o(1)$, so these data can neither confirm that the deviation disappears as $N$ grows nor rule it out.

\emph{Nearly bipartite hosts.} Including $12$ ``nearly bipartite'' hosts, obtained from a bipartite graph by a fixed fraction of switchings, in the regression on $(g-1)\gamma_*$ gives $1.09$ $[1.04,1.11]$. These hosts carry most of the leverage and leave the hypothesis as $N\to\infty$; the discrepancy may be a finite size effect, which these data cannot decide. For $g\approx3N/4$ the predicted variation is comparable with the noise.

\emph{The exponent $g-1$.} Fitting $\log\Col=\mathrm{const}+k\log Z$ over $24$ random hosts with $g=N/2$:
\begin{center}
\begin{tabular}{lcccccc}
\toprule
$N$&10&12&14&16&18&20\\
\midrule
$g-1$&4&5&6&7&8&9\\
fitted $k$&4.29&4.69&5.78&6.77&7.72&8.76\\
\bottomrule
\end{tabular}
\end{center}
Among $k\in\{g-2,g-1,g\}$, $g-1$ gives the smallest residual at every $N$. For these random hosts the fitted value stays about $0.25$ below $g-1$ for $12\le N\le20$ (it is above $g-1$ at $N=10$); the figure does not apply to other families. The mean of $\mathrm{err}$ over these hosts is between $+0.001$ and $+0.019$, and its root mean square decreases from $0.138$ ($N=10$) to about $0.009$ ($N=18,20$, where noise matters).

\emph{Part (ii)}, with exact $Z$: over the non-bipartite hosts with $g\approx N/2$, the maximum of $|\mathrm{error}|$ is $0.028$, $0.017$, $0.011$, $0.009$, $0.0066$, $0.0064$ for $N=14,16,\dots,24$.

\emph{An intermediate estimate converges slowly.} Step~(v) of the proof of Proposition~\ref{prop:gauss}, in the case P with $k=3$, concerns $P(x)=\per x$ for $3\times3$ matrices $x$. At the point $w$ with all entries $k^{-1/2}$ it says that $\mathsf r=\E_\eta\prod_vP(w+\eta_v)/P(w)^N$ satisfies $\tilde{\mathsf r}=\mathsf r\,\e^{-k/(2p)}\to1$, $p=g/N$. For $p=1/2$ and random regular hosts, we have the following.
\begin{itemize}
\item \emph{Computed} from a formal first-order expansion (not a proof): $\log\tilde{\mathsf r}=-c_N/N+O(N^{-2})$, where $c_N$, evaluated on the host used, is $19.5$, $18.4$, $17.7$, $17.2$ for $N=24,30,36,42$, and $c_N\to c\approx14.6$.
\item \emph{Measured} by Monte-Carlo, with exact hafnians: $\tilde{\mathsf r}=0.6405(58)$, $0.6932(72)$, $0.7192(76)$, $0.7502(93)$ for the same $N$ (standard errors on the last digits).
\item \emph{Fitted} on $N=24,30,36$ only: the next term, $\log\tilde{\mathsf r}\approx-c_N/N+213/N^2$. This gives $0.7500$ at $N=42$, a prediction for a size not used in the fit, but by a formula which is partly fitted. The first-order term alone gives $0.665$.
\end{itemize}
As a simple check with the limit $1$ and the constant $c=14.6$, the remaining difference $\log\tilde{\mathsf r}+c/N$, multiplied by $N^2$, is $94$, $108$, $98$ for $N=24,30,36$. So the data are compatible with the limit $1$, but this step of the proof is still off by a quarter at $N=42$, although the final formula is far more accurate at smaller sizes: the small errors in the tables above say nothing about the individual steps. The scripts are in \texttt{scripts/field}.

\emph{A bipartite control}, excluded by the hypothesis: $\mathrm{err}=0.72,0.88,1.05,1.23,1.41,1.60$ for $N=14,\dots,24$. It grows, as it should not be small.

\emph{Limits.} All data on $\Col$ and $Z$ have $N\le24$ and $g\ge N/2$: neither a small ratio $g/N$ nor large $N$ is tested, $N_0$ is not explicit, and beyond the smallest sizes the values of $\Col$ are statistical estimates.

\section*{Declaration}

\emph{Use of AI tools.} This work relies heavily on AI systems. The first ideas and notes come from Astra~6.3. The proof was completed and critically reread with Claude (Anthropic; the models Opus~5.5, Opus~5.6 and Sonnet~5.6, used through Claude Code), which also wrote this version and ran the numerical checks. The author directed the work. The rereadings were made by AI systems and are not a substitute for peer review. No independent expert has reviewed the paper. Theorem~\ref{thm:main}, Corollary~\ref{cor:union} and Theorem~\ref{thm:typical} have been verified in Lean~4, with the help of the same AI systems; the numerical computations and the figures they give have not. The formal development has been audited by a separate AI agent, not by a human expert.

\bibliographystyle{alphaurl}
\bibliography{references}

\end{document}